%% file: P3/main.tex
\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathrsfs,mathtools,microtype,booktabs,array}
\usepackage[margin=1.02in]{geometry}
\input{preamble}
\hypersetup{
	colorlinks = true,
	linkcolor  = blue,
	citecolor  = blue,
	urlcolor   = blue
}

\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/inputtheorem/begin}{\crefalias{theorem}{inputtheorem}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\AddToHook{env/standinginput/begin}{\crefalias{theorem}{standinginput}}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}

\title[{\protect\parbox{0.9\textwidth}{\protect\centering Fixed-Level TQFT Transport of Marked Handleslide Coherence:  Disjoint Cubes and a Three-Handle Pentagon}}]{Fixed-Level TQFT Transport of Marked Handleslide Coherence:\\
Disjoint Cubes and a Three-Handle Pentagon}
\author{Hao-Yu Sun}
\address{Weinberg Institute, The University of Texas at Austin, 2515 Speedway, C1600, Austin, Texas 78712, USA}
\address{SpaceXAI, USA}
\email{hkdavidsun@utexas.edu}
\date{24 August 2026}

\input{ams-metadata}

\begin{document}

\begin{abstract}
Fix an ordinary level $K\geq1$ and a fully specified family of pairwise disjoint positive handleslides on a compression body.  The main question is how a literal geometric relation becomes a literal finite-level operator relation.  We construct a finite reduced skein fibre and one normalized isomorphism
$$
Q_{K,d}:\mathcal M_{K,d}\xrightarrow{\sim}\mathcal V^+_{K,d}
$$
to the corresponding scalar-extended Walker--TQFT state space.  Reusing this map at every vertex sends the supplied weight-zero slide cylinders to $E_K$-linear automorphisms: geometric squares become operator squares, finite slide orders give the same operator, and forward/reverse maps telescope for all declared phases and integer weights.  The construction is fibrewise and makes no comparison between levels.  These operator relations transport the geometric disjoint-cube and marked-pentagon relations established in companion works; they do not constitute new geometric coherence theorems.

We then treat a fully specified positive three-handle pentagon.  Its vertex-zero compression body admits a compatible fixed-level comparison core: a rational disk-kernel cap, a normalized complementary handlebody, a reduced spine model, and one universal-construction isomorphism $Q_{K,d}^{\mathfrak q}:\mathcal M_{K,d}^{\mathfrak q}\xrightarrow{\sim}\mathcal V^+_{K,d}$. The geometric weight-zero Walker pentagon consequently has a literal operator image over \(E_K\), with explicit inverse formulas and a fixed-basis matrix corollary.  Different comparison cores are related by a typed comparison groupoid and give intertwined operator systems; no canonical comparison or literal equality between different coordinate choices is asserted.
\end{abstract}

\maketitle

\input{sections/00_introduction}
\input{sections/01_standing_inputs}
\input{sections/02_root_reduced_crosswalk}
\input{sections/03_strict_operators_phases_traces}
\input{sections/04_squares_order_matrices}
\input{sections/05_pentagon_operator_image}
\input{sections/06_scope_and_outlook}

\bibliographystyle{alpha}
\bibliography{references}

\end{document}

%% file: P3/preamble.tex
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[hidelinks]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}

\hypersetup{
  pdfauthor={Haoyu Sun},
  pdftitle={Fixed-Level TQFT Transport of Marked Handleslide Coherence: Disjoint Cubes and a Three-Handle Pentagon},
  pdfsubject={Fixed-level TQFT transport of marked handleslide coherence, disjoint cubes, and a three-handle pentagon},
  pdfkeywords={FixedLevelQuantumHandleslideCoherence2026}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{headlinetheorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{inputtheorem}[theorem]{Theorem}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\crefname{headlinetheorem}{theorem}{theorems}
\Crefname{headlinetheorem}{Theorem}{Theorems}
\crefname{inputtheorem}{theorem}{theorems}
\Crefname{inputtheorem}{Theorem}{Theorems}

\newcommand{\MKd}{\mathcal M_{K,d}}
\newcommand{\VKd}{\mathcal V^+_{K,d}}
\newcommand{\MQd}[1]{\mathcal M_{K,d}^{#1}}
\newcommand{\Qcore}[1]{Q_{K,d}^{#1}}
\newcommand{\Tcore}[2]{\mathsf T_{#1}^{K,#2}}
\newcommand{\COMPQ}{\mathrm{COMP}\text{-}Q}

%% file: P3/ams-metadata.tex
\subjclass[2020]{Primary 57K16; Secondary 57K30, 57K20}
\keywords{topological quantum field theory, handleslide coherence, skein module, anomaly normalization, fixed-level transport}
\hypersetup{pdfkeywords={topological quantum field theory, handleslide coherence, skein module, anomaly normalization, fixed-level transport}}

%% file: P3/sections/00_introduction.tex
\section{Introduction}

How does a marked handleslide relation become a literal finite-level operator
relation?  One normalized skein-to-TQFT comparison provides a common
coordinate model and avoids carrying vertex-dependent conjugations.
A projective mapping-class action would retain the relation only up to an
anomaly scalar.  We construct one normalized comparison isomorphism, reuse
it at every vertex, and retain the central factors by working in Walker's
extended cobordism category.

The geometric cube and pentagon are supplied by Papers~1 and~2.  Their literal
Walker equalities become literal \(E_K\)-linear operator equalities under
this fixed comparison.  The contribution here is its construction and exact
normalization, coefficient and anomaly control, and the typed groupoid
comparing auxiliary choices.  The chosen isomorphism, called a comparison
map below, relates two specified models; it is not a canonical identification
or a choice that may vary from vertex to vertex.

\subsection{From marked topology to the finite TQFT fibre}

The source relation lives in Walker's extended cobordism category.  Its
marked representatives determine the geometric composites, its Lagrangian
data determine the Maslov corrections, and its integer weights retain the
central anomaly.  At a fixed root, the handlebody skein module is reduced by
the negligible-color relations and compared with the finite TQFT state space
through the universal construction.  At fixed \(K\), the universal handlebody
map factors through the \(L\)-reduced skein quotient.  The exact weight-zero
\(S^3\) pairing, normalized by \(\mathcal D_K^{-1}\), proves both injectivity
and surjectivity, giving the isomorphism \(Q_{K,d}\).  Strict functoriality then
transports the already proved geometric relation without changing factor order
or discarding its weight.

Cyclotomic arithmetic enters only to fix the root, coefficient field, and
anomaly branch.  Completion theory and disk \(q\)-series belong to separate
all-level questions and are not proof dependencies here.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  obj/.style={draw,rounded corners=3pt,inner sep=4pt},
  arr/.style={-{Latex[length=2mm]},thick},
  every node/.style={font=\small}
]
  \node[obj] (M1) at (0,1.2) {\(\mathcal M_{K,d}\)};
  \node[obj] (M2) at (4.2,1.2) {\(\mathcal M_{K,d}\)};
  \node[obj] (V1) at (0,0) {\(\mathcal V^+_{K,d}\)};
  \node[obj] (V2) at (4.2,0) {\(\mathcal V^+_{K,d}\)};
  \draw[arr] (M1) -- node[above] {\(\rho^Q_{K,d}(G)\)} (M2);
  \draw[arr] (V1) -- node[above] {\(Z_K(G)\)} (V2);
  \draw[arr] (M1) -- node[left] {\(Q_{K,d}\)} (V1);
  \draw[arr] (M2) -- node[right] {\(Q_{K,d}\)} (V2);

  \node[obj,align=center,font=\scriptsize] (source) at (7.3,1.65)
    {\(H_{b\mid A\cup\{a\}}H_{a\mid A}\)\\
     \(=H_{a\mid A\cup\{b\}}H_{b\mid A}\)};
  \node[obj,align=center,font=\scriptsize] (target) at (7.3,-.65)
    {\(T^K_{b\mid A\cup\{a\}}T^K_{a\mid A}\)\\
     \(=T^K_{a\mid A\cup\{b\}}T^K_{b\mid A}\)};
  \draw[arr] (source) -- node[right=3pt,align=left,font=\scriptsize]
    {apply \(Z_K\),\\then conjugate\\by \(Q_{K,d}\)} (target);
\end{tikzpicture}
\caption{The fixed comparison square and the transported coherence relation.
The source equality is a weight-zero Walker equality proved geometrically.
The same \(Q_{K,d}\) is used on every edge; the diagram has no reverse
implication and makes no comparison between levels.}
\label{fig:geometric-to-tqft-transport}
\end{figure}

\begin{headlinetheorem}[Fixed-level transport of the disjoint handleslide cube]
\label{thm:intro-cube-transport}
Fix \(K\geq 1\) and a supplied marked disjoint handleslide cube from Paper~1.
There is one normalized comparison isomorphism \(Q_{K,d}\), reused at every
vertex, such that each geometric edge is sent to an \(E_K\)-linear
automorphism and every weight-zero geometric face is sent to a literal
operator square.  The same transport preserves the finite route equalities
and the declared forward/reverse phase and weight telescoping identities.  It
is a fixed-level image of the geometric cube and makes no comparison between
different levels.
\end{headlinetheorem}

The complete normalization and edge statements are in
Theorem~\ref{trfb1odmscoc:thm-T0}.  Its geometric input is
\cite[Theorem~1.2]{MixedPhaseDisjointHandleslideCubes2026}.

The pentagon reuses three handles, so its overlapping directions cannot be
treated as a disjoint cube.  Its geometric source is
\cite[Theorem~4.1, Proposition~12.3, Theorems~13.5 and~14.1,
    and Section~15]{CompleteMarkedPentagons2026}.
Every selected vertex-zero datum admits a rational disk-kernel cap, a
weight-zero \(S^3\) complement, a reduced spine model, and a single comparison
isomorphism.  Two such models compare through their common TQFT fibre and
intertwine every Walker endocylinder.  Applying this comparison core and the
strict-functor theorem directly to the geometric Walker pentagon gives the
second result.

\begin{headlinetheorem}[Fixed-level transport of the marked handleslide pentagon]
\label{thm:intro-pentagon-transport}
Fix \(K\geq 1\) and a selected marked three-handle pentagon from Paper~2.
A compatible comparison core transports its weight-zero Walker relation to
the literal \(E_K\)-linear operator equality
\[
 \Tcore{B\star}{\mathfrak q}\Tcore{0B}{\mathfrak q}
 =\Tcore{AC\star}{\mathfrak q}\Tcore{AAC}{\mathfrak q}
  \Tcore{0A}{\mathfrak q},
\]
with no projective scalar.  Comparison cores for the same TQFT fibre give
intertwined operator systems and satisfy the corresponding comparison
groupoid law; no canonical coordinate choice is asserted.
\end{headlinetheorem}

Theorem~\ref{thm:operator-pentagon} gives the operator equality, and
Theorem~\ref{thm:crosswalk-choice-comparison} gives the change of comparison
data.  These complement the finite-order relations for independent supports
without inferring overlapping coherence from disjoint squares.

\subsection{Established inputs and scope}

Przytycki's skein-module framework provides the algebraic starting point
\cite[Definition~2.1]{Przytycki1999}, while BHMV supplies the
Kauffman-bracket TQFT, universal construction, and handlebody presentations
\cite[Theorem~1.4 and Proposition~1.9]{BHMV1995}.  At the chosen root,
admissibly colored banded trivalent graphs give finite state-space coordinates
in the BHMV theory \cite[Theorem~4.11]{BHMV1995}; the evaluation and
recoupling conventions are those of Masbaum--Vogel
\cite[Theorems~1--3 and Section~2]{MasbaumVogel1994}.  Walker supplies the
integral-weight and Lagrangian extension
\cite[Definitions~1.1--1.6]{Walker1991}, with the Maslov-corrected
mapping-cylinder convention of Gilmer--Masbaum
\cite[Equations~(1)--(2) and Sections~9 and~11]{GilmerMasbaum2013}.
The paper does not claim a new TQFT, skein module, recoupling theory, central
extension, or geometric cube or pentagon.

\subsection{Organization}

Section~\ref{sec:standing-inputs} fixes the geometric, Walker, skein, and TQFT
interfaces.  Sections~\ref{trfb1odmscoc:sec-root-reduced-crosswalk}--
\ref{trfb1odmscoc:sec-squares-order-matrices-scope} construct the fixed comparison
map and prove the ordinary operator theorem.  Section~\ref{sec:complete-pentagon}
constructs the compatible pentagon comparison package, proves the five-edge
operator relation, and compares different auxiliary choices.  The final
section separates this fixed-level bridge from higher coherence and from the
all-level program.

%% file: P3/sections/01_standing_inputs.tex
\section{The disjoint-cube input and fixed-level quantum conventions}
\label{sec:standing-inputs}

The operator construction begins from the marked cube, its common homological
Lagrangian, and fixed Walker/TQFT conventions.  These data are transported,
not reproved.
We call the subset-zero datum the \emph{reference} datum; the word
``old'' is retained in formulas inherited from the source notation and has
the same meaning.

\subsection{Specified disjoint handleslide cubes with complete markings}

For \(n\geq1\), write \([n]=\{1,\ldots,n\}\).  Fix integers
\(g\geq1\), \(s\geq1\), and \(k\geq2s\).  Let
\[
  X=\Sigma_g^{\mathrm{out}},\qquad
  Y=\Sigma_{g+k}^{\mathrm{out}},\qquad d=g+k\geq3,
\]
and let \(W:X\to Y_{\mathrm{geom}}\) be a completed compression body with
\(k\) ordered product handles.  Fix an injective assignment
\(a\mapsto(i_a,j_a)\) from \([s]\) to ordered handle pairs such that all
\(2s\) active labels are distinct.  Assume that this family satisfies all
protected-sector hypotheses of the geometric cube theorem cited below.  In
particular, each of the corresponding \(s\) protected standard sectors carries
the complete local data and the prescribed positive product-zero-framed slide,
and their closures, including every protected product neighborhood and full
interface collar, are pairwise disjoint.  The one-holed-torus phase-support
collars of all \(k\) old marked rows are pairwise disjoint and disjoint from the
old-region marking.

Let \(\lambda_g\subset H_1(X;\mathbb Q)\) be the old disk-kernel
Lagrangian.  The old-region marking fixes a symplectic inclusion
\[
 \iota_X:H_1(X;\mathbb Q)\hookrightarrow H_1(Y;\mathbb Q),
 \qquad
 \lambda_g^Y:=\iota_X(\lambda_g).
\]
Let \(m_t,\ell_t\) be the meridian--longitude row of the \(t\)-th product
handle.  The complete old marking supplies pairwise-disjoint one-holed-torus
phase-support collars and the symplectic splitting
\begin{equation}
 H_1(Y;\mathbb Q)
 =\iota_X\bigl(H_1(X;\mathbb Q)\bigr)\oplus
  \bigoplus_{t=1}^k
   \operatorname{span}_{\mathbb Q}\{[m_t],[\ell_t]\}.
 \label{eq:standing-homology-splitting}
\end{equation}
Put
\begin{equation}
  \Lambda=\lambda_g^Y\oplus
  \bigoplus_{t=1}^{k}\mathbb Q[m_t]
  \subset H_1(Y;\mathbb Q).
  \label{eq:standing-lambda}
\end{equation}

We take \cite[Theorem~1.2]{MixedPhaseDisjointHandleslideCubes2026} as the following
independent geometric input.

\begin{inputtheorem}[Disjoint positive handleslide cube with complete markings]
\label{input:geometric-cube}
For every subset \(A\subseteq[s]\), there is a completed marked vertex
\(\mathfrak C_A\) and a parameterization \(p_A:\partial_+W\to Y\).  For
every \(a\notin A\), there is a supported orientation-preserving map
\(F_{a\mid A}:(W,\mathfrak C_A)\to(W,\mathfrak C_{A\cup\{a\}})\) and an
outgoing map
\begin{equation}
  h_{a\mid A}
  =p_{A\cup\{a\}}
   \bigl(F_{a\mid A}|_{\partial_+W}\bigr)p_A^{-1}.
  \label{eq:standing-edge-map}
\end{equation}
The maps have the identity germ on the full interface collar and fix the
incoming boundary, old region, other protected sectors, and unused handles
pointwise.  They
preserve \(\Lambda\) in both directions.  Hence
\begin{equation}
  H_{a\mid A}=C_Y(h_{a\mid A},0):(Y,\Lambda)\longrightarrow(Y,\Lambda)
  \label{eq:standing-walker-edge}
\end{equation}
is a well-typed weight-zero Walker cylinder.

For distinct \(a,b\notin A\), the supported maps form a literal
complete-marked square, and the corresponding cylinders satisfy
\begin{equation}
  H_{b\mid A\cup\{a\}}H_{a\mid A}
  =H_{a\mid A\cup\{b\}}H_{b\mid A}
  \label{eq:standing-source-square}
\end{equation}
with both composite weights zero.  The same package supplies the completed
endpoint phase cylinders, the independently typed forward and reverse
cobordisms, their edge covariances, finite order independence, and
telescoping, for arbitrary label-indexed integer weights.
\end{inputtheorem}

Its content is geometric: the square is established before any quantum
operator is formed.
In particular, the operator equalities below are one-way images of these
source equalities.

\subsection{Walker cylinders and Maslov weights}

The boundary surface is equipped with the rational Lagrangian \(\Lambda\).
For mapping classes \(f,g\) and integer weights \(m,n\), our convention is
\begin{equation}
 C_Y(g,n)C_Y(f,m)
 =C_Y\!\left(gf,n+m-
 \mu_Y(f_*\Lambda,\Lambda,(g^{-1})_*\Lambda)\right),
 \label{eq:standing-walker-product}
\end{equation}
with the right factor acting first; see
\cite[Equation~(2) and Section~9]{GilmerMasbaum2013} for this exact sign and
order convention, and \cite[Definitions~1.1--1.6]{Walker1991} for the
extended-cobordism framework.  Repeated Lagrangians give zero Maslov index, but
that vanishing is checked at each seam needed below rather than silently
assumed.

\subsection{Fixed-level TQFT, reduction, and universal construction}

We use the connected-surface Kauffman-bracket TQFT and handlebody
presentations of BHMV
\cite[Theorem~1.4 and Proposition~1.9]{BHMV1995}, in the
integral-weight/\linebreak[4]{}Lagrangian formulation of
\cite[Section~11, especially Remark~11.3]{GilmerMasbaum2013}.  The input is
the coefficient ring at the selected even root, finite state modules,
nondegenerate duality, surjective handlebody skein maps, and strict
functoriality on extended cobordisms.

We also use the accompanying positive rank,
weight-zero \(S^3\) normalization, and the selected anomaly branch.  Their
exact formulas are derived in Proposition~\ref{trfb1odmscoc:prop-root}; the
branch is not reconstructed from its square alone.

At a primitive \(4L\)-th root, reduction uses the local
\(f_{L-1}\)-relations, the finite admissible colored-spine basis, and the
nondegenerate complementary-handlebody bracket
\cite[Proposition~3.3(i) and Theorem~4.11]{BHMV1995}; trivalent evaluations
follow \cite{MasbaumVogel1994}.  The declared boundary Lagrangian remains
distinct from the actual disk kernel.

The universal-construction input is only the radical mechanism: a handlebody
skein is zero in the state module exactly when it pairs trivially with every
opposite handlebody state.  No odd-prime lattice or all-level completion is
imported.

%% file: P3/sections/02_root_reduced_crosswalk.tex
\section{Root normalization, reduced fibres, and cube comparison}
\label{trfb1odmscoc:sec-root-reduced-crosswalk}

The first algebraic obstruction is finiteness: the geometric surface has a
natural skein module, but the operator theorem needs a finite fibre at one
fixed level.  This section constructs the normalized reduced source and one
comparison isomorphism from the reduced skein model to the fixed-level TQFT
state space.  That map is fixed once and reused at every vertex rather than
rebuilt along the cube.

We retain the quantifier order and notation fixed in
Section~\ref{sec:standing-inputs}.
In particular, the ordinary level \(K\) is fixed before a surface, a
handlebody, or a state space is constructed.  The coefficient ring and even-\(p\) fixed-level theory are kept together
with their handlebody skein surjections and duality.  The positive rank,
weight-zero \(S^3\) value, and anomaly branch fix how the complementary
pairing is normalized.  The geometric cube contributes only the reference
compression body.  On its skein module, the \(L\)-reduced quotient has a
finite admissible spine basis and a nondegenerate complementary bracket;
these are the ingredients that make the normalized comparison invertible.
The Walker boundary-Lagrangian and gluing-weight conventions remain in
force.  Surjectivity and TQFT duality identify the universal kernel with the
pairing radical.  The local reduced relations then make the map descend,
and nondegeneracy of the reduced complementary bracket proves injectivity.

\subsection{Root, ring, field, and the raw-field obstruction}

\begin{proposition}[Exact root and coefficient normalization]
\label{trfb1odmscoc:prop-root}
Fix \(K\geq1\), and put
\begin{equation}
 L:=K+2,\qquad p:=2L,\qquad
 \zeta_K:=\exp\!\left(\frac{\pi i}{2L}\right),\qquad
 A_K:=-\zeta_K .
\label{trfb1odmscoc:eq-root-data}
\end{equation}
Then \(A_K\) is a primitive \(4L\)-th root, the even-\(p\) palette is
\(\{0,\ldots,K\}\), and the anomaly data are
\begin{equation}
\begin{split}
 \mathcal D_K&=\frac{\sqrt{L/2}}{\sin(\pi/L)}>0,\\
 \Delta_K&=\mathcal D_K
   \exp\!\left(-\frac{3\pi iK}{4L}\right),\\
 \kappa_K&=\mathcal D_K\Delta_K^{-1}
   =\exp\!\left(\frac{3\pi iK}{4L}\right).
\end{split}
\label{trfb1odmscoc:eq-anomaly-data}
\end{equation}
Moreover,
\begin{equation}
 \kappa_K^2=A_K^{-6-p(p+1)/2},
\label{trfb1odmscoc:eq-root-square}
\end{equation}
where the positive-exponent formula in
\eqref{trfb1odmscoc:eq-anomaly-data}, rather than the square alone, fixes
the branch.  With
\begin{equation}
 F_K:=\mathbb Q(A_K),\qquad
 E_K:=\mathbb Q(A_K,\kappa_K),\qquad
 k_{p,K}:=\mathbb Z[1/p,A_K,\kappa_K]\subset E_K,
\label{trfb1odmscoc:eq-coefficient-rings}
\end{equation}
complex conjugation restricts to the involution
\(\iota_K(A_K)=A_K^{-1}\),
\(\iota_K(\kappa_K)=\kappa_K^{-1}\), and
\begin{equation}
 \boxed{\;
 Z_p(S^3,w=0)=\mathcal D_K^{-1}
 \in k_{p,K}\cap E_K^\times .
 \;}
\label{trfb1odmscoc:eq-r1f}
\end{equation}
For every connected extended surface \((Y,\Lambda)\), the central cylinder
\(W_Y=C_Y(\operatorname{id}_Y,1)\) satisfies
 \begin{equation}
 (E_K\otimes_{k_{p,K}}Z_p)(W_Y)
   =\kappa_K\operatorname{id}_{E_K\otimes_{k_{p,K}}V_p(Y,\Lambda)}.
\label{trfb1odmscoc:eq-central-weight}
\end{equation}
Finally, at \(K=1\) one has
\(\kappa_1\notin F_1\); hence \(F_K\) cannot uniformly replace \(E_K\).

After these data have been fixed, take \(g\geq1\), \(s\geq1\),
\(k\geq2s\), and \(d=g+k\geq3\), and import one datum supplied by
Input Theorem~\ref{input:geometric-cube}
with
\[
 X=\Sigma_g^{\mathrm{out}},\qquad
 Y=\Sigma_d^{\mathrm{out}},\qquad
 \Lambda=\lambda_g^Y\oplus
 \bigoplus_{t=1}^{k}\langle[m_t]\rangle_{\mathbb Q}.
\]
Here \(k\) counts handle sites and is unrelated to the coefficient ring
\(k_{p,K}\), while \(s\) counts slides and \([s]\) is the set of slide
indices.  Retain all source vertices \(\mathfrak C_A\), \(A\subseteq[s]\).
For every supplied vertex \(A\subseteq[s]\) and every \(a\notin A\),
retain, exactly as source data,
\[
 H_{a\mid A}=C_Y(h_{a\mid A},0),
\]
together with all endpoint phase cylinders, all completed forward and
reverse traces, all literal Walker squares, and the supplied common total
cylinder \(H_{[s]}\).  This section makes no assertion about their linear
images.  Fix also the low cap \(B_g\) with its fixed boundary
parameterization, regarded as the weight-zero extended cobordism
\(B_g^{(0)}:\varnothing\to(X,\lambda_g)\), with disk kernel
\(\lambda_g\), and distinguish
\begin{equation}
\begin{aligned}
 V^+_{p,K}&:=V_p(Y,\Lambda),&
 \mathcal V^+_{K,d}&:=E_K\otimes_{k_{p,K}}V^+_{p,K},\\
 V^-_{p,K}&:=V_p(X,\lambda_g),&
 \mathcal V^-_{K,g}&:=E_K\otimes_{k_{p,K}}V^-_{p,K}.
\end{aligned}
\label{trfb1odmscoc:eq-state-space-types}
\end{equation}
\end{proposition}

\begin{proof}
\emph{Anomaly branch.}
The normalization is BHMV's \(\eta\) and unknot formula in
\cite[Section~2, pp.~897--898, formula~(*) and the definition of \(\eta\)]{BHMV1995},
with \(p=2L\), palette \(0,\ldots,K\), and \(A=A_K\).
BHMV's anomaly parameter has cube \(\kappa_K\), the weight-one
character in \cite[Section~11]{GilmerMasbaum2013}; thus
\(\eta=\mathcal D_K^{-1}\) and
\(\langle U_{-1}(\Omega_p)\rangle=\Delta_K\).
With the displayed positive branch, the anomaly rank formula is the first
line of \eqref{trfb1odmscoc:eq-anomaly-data}.  Since \(L\geq3\),
\(\sin(\pi/L)>0\), so this is the positive rank.  The same calibration
gives
\[
 \Delta_K\mathcal D_K^{-1}
 =\exp\!\left(-\frac{3\pi i(L-2)}{4L}\right).
\]
As \(K=L-2\), this proves the second line and, after inversion, the third
line of \eqref{trfb1odmscoc:eq-anomaly-data}.  In particular it selects
\(\kappa_K\), not its negative.

\emph{Root-square identity.}
For the square convention, note first that
\(-1=\zeta_K^{2L}\), hence \(A_K=\zeta_K^{2L+1}\).  With \(p=2L\) and
\(K=L-2\), direct integer arithmetic gives
\begin{equation}
 (2L+1)\bigl(-6-L(2L+1)\bigr)-3(L-2)
 =-4L(L^2+L+4).
\label{trfb1odmscoc:eq-exponent-bridge}
\end{equation}
The two exponents are therefore congruent modulo the order \(4L\) of
\(\zeta_K\), and
\[
 A_K^{-6-p(p+1)/2}
 =\zeta_K^{\,3K}
 =\exp\!\left(\frac{3\pi iK}{2L}\right)
 =\kappa_K^2.
\]
This proves \eqref{trfb1odmscoc:eq-root-square} without weakening
\eqref{trfb1odmscoc:eq-exponent-bridge} to an unspecified congruence
representative.

\emph{Coefficient field and involution.}
The ring inclusion in \eqref{trfb1odmscoc:eq-coefficient-rings} is
literal: \(1/p\in\mathbb Q\subset E_K\), and both displayed generators
belong to \(E_K\).  Complex conjugation in \(\mathbb C\) inverts the two
roots of unity \(A_K\) and \(\kappa_K\), so it preserves \(E_K\) and has
the asserted values.

\emph{Vacuum normalization and central weight.}
The BHMV normalization \cite[Section~2, p.~898]{BHMV1995} identifies the invariant of the empty,
weight-zero \(S^3\) with
\(\mathcal D_K^{-1}\).  On the other hand the fixed-level TQFT is defined over
\(k_{p,K}\) and has \(V_p(\varnothing)=k_{p,K}\).  The same closed
cobordism therefore has its value in \(k_{p,K}\).  Equality with the
nonzero number \(\mathcal D_K^{-1}\) proves both the source-ring
membership and invertibility in \eqref{trfb1odmscoc:eq-r1f}; the
membership is not inferred merely from later scalar extension.
The weight convention of \cite[Section~11]{GilmerMasbaum2013} says that increasing a cobordism weight by one multiplies its
map by \(\kappa_K\).  Applying this to the identity cylinder and then
extending scalars proves \eqref{trfb1odmscoc:eq-central-weight}; integer
weights, including negative ones, act by the corresponding powers because
\(\kappa_K\in E_K^\times\).

\emph{Root order and reduced palette.}
Also,
\[
 \gcd(2L+1,4L)=\gcd(2L+1,2)=1,
\]
so \(A_K=\zeta_K^{2L+1}\) is primitive of order \(4L\).  The fixed-level TQFT
even-\(p=2K+4\) palette is consequently
\(\{0,\ldots,K\}\).  This proves the root-order assertion and fixes the
reduced convention used below.

\emph{The raw-field obstruction.}
It remains to check the raw-field obstruction.  For \(K=1\), \(L=3\),
\[
 A_1=-\zeta_{12}=\zeta_{12}^{\,7},\qquad
 F_1=\mathbb Q(\zeta_{12})=\mathbb Q(i,\sqrt3),\qquad
 \kappa_1=e^{\pi i/4}=\zeta_8.
\]
If \(\zeta_8\) belonged to \(F_1\), then
\(\sqrt2=\zeta_8+\zeta_8^{-1}\) would belong to the maximal real
subfield
\[
 F_1^+=\mathbb Q(\zeta_{12}+\zeta_{12}^{-1})
      =\mathbb Q(\sqrt3).
\]
But if \(\sqrt2=a+b\sqrt3\) with \(a,b\in\mathbb Q\), squaring forces
\(2ab=0\).  The alternatives would make either \(a^2=2\) or
\(b^2=2/3\), neither of which has a rational solution.  Thus
\(\sqrt2\notin\mathbb Q(\sqrt3)\), a contradiction.  Hence
\(\kappa_1\notin F_1\).

\emph{Geometric and module types.}
Finally, \(d=g+k\geq1+2=3\).  The surfaces, \(\Lambda\), and the
weight-zero source cylinders are the supplied geometric-cube data, while the cap
and its disk kernel are fixed before the high handlebody is formed.
Equation \eqref{trfb1odmscoc:eq-state-space-types} is then simply the
typed TQFT source-module/scalar-extension distinction.  This completes
the root, ring, field, anomaly, involution, and coefficient-field claims
stated above.
\end{proof}

\subsection{The old handlebody and its reduced fibre}

The old vertex is the anchor for all later TQFT transport.  Topologically, the
fixed low cap is attached to the reference compression body first; algebraically,
its disk kernel is identified and root-of-unity reduction is then imposed.
Only after the reduced fibre and its complementary pairing are available is
the common scalar extension used to define the comparison map.  This order is
why later vertices reuse one fixed comparison rather than acquiring separate
vertex-dependent maps.

\begin{proposition}[Old cap, disk kernel, reduction, and spine basis]
\label{trfb1odmscoc:prop-cap-red}
Glue the fixed low cap, through its fixed boundary parameterization, to
the common geometric-cube compression body in the reference chart
\(\mathfrak C_\varnothing\), and use the fixed old incoming and outgoing
parameterizations:
\begin{equation}
 H_{\varnothing,d}:=
 B_g\cup_X(W,\mathfrak C_\varnothing),\qquad
 \partial H_{\varnothing,d}\xrightarrow{\,p_\varnothing\,}Y.
\label{trfb1odmscoc:eq-old-handlebody}
\end{equation}
Then \(H_{\varnothing,d}\) is a genus-\(d\) handlebody, and, when assigned
weight zero,
\[
 H_{\varnothing,d}^{(0)}:
 \varnothing\longrightarrow(Y,\Lambda)
\]
has
\begin{equation}
 \ker\!\left(H_1(Y;\mathbb Q)\longrightarrow
 H_1(H_{\varnothing,d};\mathbb Q)\right)=\Lambda.
\label{trfb1odmscoc:eq-old-disk-kernel}
\end{equation}

There is a fixed parameterized complementary handlebody
\(H_{\varnothing,d}^{\mathrm c}\) such that
\(H_{\varnothing,d}\cup_YH_{\varnothing,d}^{\mathrm c}=S^3\).
It is used with weight zero as
\[
 (H_{\varnothing,d}^{\mathrm c})^{(0)}:
 \varnothing\longrightarrow(\overline Y,\Lambda).
\]
Here \(\Lambda\) is its \emph{declared boundary Lagrangian}; its actual
disk kernel is a different, complementary Lagrangian.

For one fixed banded trivalent spine
\(\Gamma_{\varnothing,d}\subset H_{\varnothing,d}\), let
\begin{equation}
 \mathcal S^{\mathrm{red}}_{K,d}
 :=\mathcal S_{A_K}(H_{\varnothing,d})/
 \langle f_{L-1}\text{-relations}\rangle .
\label{trfb1odmscoc:eq-reduced-quotient}
\end{equation}
Then
\begin{equation}
 \mathcal B_{K,d}
 =\{(\Gamma_{\varnothing,d})_c:
 c\text{ is \(L\)-admissible}\}
\label{trfb1odmscoc:eq-old-spine-basis}
\end{equation}
is a finite basis: every edge color is in \(\{0,\ldots,K\}\), every
vertex sum is even, the triangle inequalities hold, and the sum is at
most \(2K\).  The ordinary old fibre
\begin{equation}
 \mathcal M_{K,d}:=
 E_K\otimes_{F_K}\mathcal S^{\mathrm{red}}_{K,d}
\label{trfb1odmscoc:eq-reduced-fibre}
\end{equation}
is finite-dimensional, its displayed basis has nonzero double-handlebody
norms after scalar extension, and the reduced pairing with the
complementary handlebody is nondegenerate.

For \(U=B_g,H_{\varnothing,d},H_{\varnothing,d}^{\mathrm c}\), there is
the canonical base-change identification
\begin{equation}
 E_K\otimes_{k_{p,K}}\mathcal S_{k_{p,K}}(U)
 \cong
 E_K\otimes_{F_K}\mathcal S_{A_K}(U).
\label{trfb1odmscoc:eq-skein-base-change}
\end{equation}
\end{proposition}

\begin{proof}
Topologically, the reference compression body is obtained from
\(X\times[0,1]\) by the \(k\) fixed handle sites, whose co-cores have
old meridians \(m_1,\ldots,m_k\).  Gluing \(B_g\) to the incoming
boundary therefore attaches those \(k\) one-handles to the genus-\(g\)
handlebody.  The result is a genus-\(g+k=d\) handlebody, proving the first
assertion of \eqref{trfb1odmscoc:eq-old-handlebody}.

Every class in \(\lambda_g^Y\) is the old-region image of a class in
\(\lambda_g\) and dies in \(B_g\), while every \(m_t\) bounds
the corresponding co-core disk.  Thus \(\Lambda\) is contained in the
kernel in \eqref{trfb1odmscoc:eq-old-disk-kernel}.  The inclusion of the
boundary of a genus-\(d\) handlebody onto the handlebody is surjective on
rational first homology and has a \(d\)-dimensional kernel.  The direct
sum defining \(\Lambda\) has dimension \(g+k=d\).  The inclusion is
therefore an equality.  Assigning weight zero is part of the fixed
extended cobordism and introduces no scalar.

Choose the fixed standard complementary handlebody used by the reduced
pairing.  Walker's extended-cobordism formalism permits the boundary Lagrangian of an extended
three-manifold to be declared independently of its disk kernel, so its
boundary is declared to be \((\overline Y,\Lambda)\) and its weight is
set to zero \cite[Section~2]{GilmerMasbaum2013}.  Throughout, complementary
disk kernels are transported through
the identity-on-chains vector-space identification
\[
 \operatorname{or}_Y:H_1(\overline Y;\mathbb Q)
 \xrightarrow{\cong}H_1(Y;\mathbb Q)
\]
before they are compared with subspaces of \(H_1(Y;\mathbb Q)\) or entered
in a Maslov index; this identification reverses the intersection pairing.
To keep the two notions visibly distinct, write
\[
 \Lambda^{\mathrm c}:=
 \operatorname{or}_Y\!\left(
 \ker\!\left(H_1(\overline Y;\mathbb Q)\longrightarrow
 H_1(H_{\varnothing,d}^{\mathrm c};\mathbb Q)\right)\right)
 \subset H_1(Y;\mathbb Q).
\]
The Mayer--Vietoris sequence for
\(S^3=H_{\varnothing,d}\cup_YH_{\varnothing,d}^{\mathrm c}\) identifies
\(H_1(Y;\mathbb Q)\) with the direct sum of the first homologies of the
two handlebodies.  Hence
\(\Lambda\cap\Lambda^{\mathrm c}=0\), and both summands have dimension
\(d\).  In particular \(\Lambda^{\mathrm c}\neq\Lambda\); only the
declared boundary Lagrangian of the complement is \(\Lambda\).

Because \(A_K\) is primitive of order \(4L\), the reduction root hypothesis
holds with its source parameter \(r=L\).  Its negligible relation is
therefore exactly \(f_{L-1}\), and its allowed colors are
\(0,\ldots,L-2=K\).  Root-of-unity reduction gives the admissible colored-spine basis.
Its admissibility inequality is a strict vertex-sum inequality
\(<2L-2\); the sum is even, so this is equivalent to the bound
\(\leq2L-4=2K\) stated above.  A finite graph and a finite palette give
only finitely many such colorings.

The reduced-spine orthogonality formula expresses every diagonal norm as a
quotient of quantum dimensions and theta evaluations.  All quantum
integers occurring for an \(L\)-admissible coloring are nonzero at a
primitive \(4L\)-th root, and the theta formula is nonzero.  Thus every
norm is nonzero.  Its complementary-handlebody linking proposition makes
the bilinear bracket pairing nondegenerate.  Extending the corresponding
matrices from \(F_K\) to the field \(E_K\) preserves their nonzero
determinants, proving all assertions about
\(\mathcal M_{K,d}\).

Finally, a Kauffman-bracket skein module is presented by isotopy classes
of banded links and the local bracket relations, whose coefficients use
only \(A_K^{\pm1}\).  Extending either the \(k_{p,K}\)-presentation or the
\(F_K\)-presentation to their common field \(E_K\) therefore produces the
same \(E_K\)-module presentation.  The identity on link classes gives
\eqref{trfb1odmscoc:eq-skein-base-change}.  No spine or basis at any
other vertex has been introduced.
\end{proof}

\subsection{Quotient-first finiteness of the low state space}

The low state space is deliberately treated before coordinates.  The cap
first gives a surjection onto the TQFT fibre, while the reduced relations
produce a finite source; this establishes finiteness without selecting a low
spine basis or claiming injectivity.  The next factorization isolates the
universal-radical and complementary-pairing argument that will later justify
the fixed comparison map.

\begin{proposition}[Low-fibre finiteness before coordinates]
\label{trfb1odmscoc:prop-low-fin}
The weight-zero cap induces the typed surjection
\begin{equation}
\begin{aligned}
 q^-_{K,g}:\;
 E_K\otimes_{k_{p,K}}\mathcal S_{k_{p,K}}(B_g)
 &\twoheadrightarrow\mathcal V^-_{K,g},\\
 a\otimes x&\longmapsto
 a\otimes Z_p(B_g^{(0)},x)(1).
\end{aligned}
\label{trfb1odmscoc:eq-low-surjection}
\end{equation}
It kills every local \(f_{L-1}\)-relation and consequently factors as a
surjection
\begin{equation}
 E_K\otimes_{F_K}
 \mathcal S^{\mathrm{red}}_{A_K}(B_g)
 \twoheadrightarrow\mathcal V^-_{K,g},
 \qquad
 \boxed{\dim_{E_K}\mathcal V^-_{K,g}<\infty.}
\label{trfb1odmscoc:eq-low-fin}
\end{equation}
This conclusion chooses no low spine basis and asserts no injectivity.
\end{proposition}

\begin{proof}
 Handlebody surjectivity first presents the low state space as an image of
the skein module.  Complementary-handlebody testing makes the local
reduced relation vanish after gluing, so the map factors through the
reduced quotient; a finite admissible spanning family then proves
finite-dimensionality of the image without choosing a basis or claiming
injectivity.

The fixed-level TQFT handlebody presentation is surjective for every handlebody
whose boundary is the connected extended surface in question; it does
not require the declared boundary Lagrangian to equal the handlebody disk
kernel \cite[Remark~11.3]{GilmerMasbaum2013}.  Apply it to \(B_g^{(0)}\).
Extension of scalars is right exact,
so its scalar extension is precisely the surjection
\eqref{trfb1odmscoc:eq-low-surjection}.

Let \(n\) be a local relation containing \(f_{L-1}\).  Pair its TQFT
state with an arbitrary state of the oppositely oriented surface.
The latter state has a handlebody-skein representative by the same
TQFT surjectivity.  After gluing, the resulting closed skein still
contains the local \(f_{L-1}\)-relation.  The reduced vanishing trace says
that its evaluation is zero.  Since the TQFT duality pairing is
nondegenerate, the state of \(n\) is zero.  Thus
\eqref{trfb1odmscoc:eq-low-surjection} kills the entire negligible
submodule and factors through the reduced quotient.  Using
\eqref{trfb1odmscoc:eq-skein-base-change} gives the source displayed in
\eqref{trfb1odmscoc:eq-low-fin}.

The root-of-unity reduction argument supplies a finite spanning family indexed
by the \(L\)-admissible colorings of any finite handlebody spine.
Therefore the source of the factored map is finite-dimensional, and its
surjective image is finite-dimensional.  Only a spanning family was
used; no low basis, comparison map, or injectivity statement has been made.
\end{proof}

\subsection{The normalized universal pairing and one comparison map}

Set
\[
\begin{aligned}
 \mathscr U_{K,d}
 &:=E_K\otimes_{k_{p,K}}
   \mathcal S_{k_{p,K}}(H_{\varnothing,d}),\\
 \mathscr U^{\mathrm c}_{K,d}
 &:=E_K\otimes_{k_{p,K}}
   \mathcal S_{k_{p,K}}(H_{\varnothing,d}^{\mathrm c}),\\
 \mathcal V^{\mathrm c}_{K,d}
 &:=E_K\otimes_{k_{p,K}}V_p(\overline Y,\Lambda).
\end{aligned}
\]

\begin{proposition}[Exact pairing, factorization, and both kernels]
\label{trfb1odmscoc:prop-q-pair}
The two weight-zero handlebodies give maps
{\small
\begin{equation}
\begin{aligned}
 q^{\mathrm{univ}}_{K,d}:\mathscr U_{K,d}
 &\cong E_K\otimes_{F_K}
   \mathcal S_{A_K}(H_{\varnothing,d})
   \twoheadrightarrow\mathcal V^+_{K,d},&
 a\otimes x&\longmapsto
 a\otimes Z_p(H_{\varnothing,d}^{(0)},x)(1),\\
 q^{\mathrm c,\mathrm{univ}}_{K,d}:\mathscr U^{\mathrm c}_{K,d}
 &\cong E_K\otimes_{F_K}
   \mathcal S_{A_K}(H_{\varnothing,d}^{\mathrm c})
   \twoheadrightarrow\mathcal V^{\mathrm c}_{K,d},&
 b\otimes y&\longmapsto
 b\otimes
 Z_p((H_{\varnothing,d}^{\mathrm c})^{(0)},y)(1).
\end{aligned}
\label{trfb1odmscoc:eq-universal-maps}
\end{equation}
}
For \(a,b\in E_K\) and coefficient-ring skeins \(x,y\) in the displayed
handlebodies, the scalar-extended evaluation pairing is exactly
\begin{equation}
 \boxed{\;
 \operatorname{ev}_{Y,K}\!\left(
 q^{\mathrm{univ}}_{K,d}(a\otimes x),
 q^{\mathrm c,\mathrm{univ}}_{K,d}(b\otimes y)\right)
 =ab\,\mathcal D_K^{-1}
   \langle x\cup y\rangle_{A_K}.
 \;}
\label{trfb1odmscoc:eq-q-pair}
\end{equation}

If \(\mathscr N_{K,d}\subset\mathscr U_{K,d}\) denotes the
\(E_K\)-span of the local \(f_{L-1}\)-relations, then
\begin{equation}
 \mathscr N_{K,d}\subseteq
 \ker(q^{\mathrm{univ}}_{K,d})
 =\operatorname{Rad}_{\mathrm{left}}(\beta^{\mathrm{univ}}_{K,d}),
\label{trfb1odmscoc:eq-universal-radical}
\end{equation}
where
\(\beta^{\mathrm{univ}}_{K,d}(u,v)
=\operatorname{ev}_{Y,K}
(q^{\mathrm{univ}}_{K,d}(u),
 q^{\mathrm c,\mathrm{univ}}_{K,d}(v))\).
Consequently the first map in
\eqref{trfb1odmscoc:eq-universal-maps} descends to a surjection
\begin{equation}
 \overline q_{K,d}:\mathcal M_{K,d}
 \twoheadrightarrow\mathcal V^+_{K,d}.
\label{trfb1odmscoc:eq-q-factor}
\end{equation}
The two required kernel inclusions are, with every scalar extension
understood as displayed above,
\begin{equation}
\begin{split}
 \ker(q^{\mathrm{univ}}_{K,d})
 &\supseteq \mathscr N_{K,d},\\
 \ker(\overline q_{K,d})
 &\subseteq
 \operatorname{Rad}_{\mathrm{left}}
   \langle-,-\rangle_{\mathrm{red},E_K}=0 .
\end{split}
\label{trfb1odmscoc:eq-q-kernel-inclusions}
\end{equation}
\end{proposition}

\begin{proof}
The two kernel inclusions serve different purposes.  Vanishing of the local
reduced relations makes the universal map factor through the reduced
quotient; nondegeneracy of the reduced pairing proves that the descended
map is injective.  The exact gluing scalar connects the TQFT pairing to the
bracket used in both steps.

Surjectivity and the formulas in
\eqref{trfb1odmscoc:eq-universal-maps} are the fixed-level TQFT handlebody
presentation applied separately to \(H_{\varnothing,d}^{(0)}\) and to
\((H_{\varnothing,d}^{\mathrm c})^{(0)}\), followed by scalar extension.
This is why the source ring, the weight, the value on \(1\), and the
target scalar extension all appear explicitly.

We next compute the gluing normalization.  Let
\(\Lambda^{\mathrm c}\) be the actual disk kernel of the complementary
handlebody, as in the proof of Proposition
\ref{trfb1odmscoc:prop-cap-red}.  In the Walker gluing formula the three
Lagrangians are
\[
 \lambda_{H_{\varnothing,d}}(Y)=\Lambda,\qquad
 \lambda(Y)=\Lambda,\qquad
 \lambda_{H_{\varnothing,d}^{\mathrm c}}(\overline Y)
 =\Lambda^{\mathrm c}.
\]
Thus the glued weight is
\[
 0+0-\mu_Y(\Lambda,\Lambda,\Lambda^{\mathrm c})=0,
\]
because a Maslov index with two equal entries vanishes.  Notice that this
calculation uses the equality between the \emph{old} disk kernel and the
declared boundary Lagrangian; it does not identify the complementary disk
kernel with either one.

The glued closed manifold is consequently the weight-zero \(S^3\), with
skein \(x\cup y\).  The Kauffman-bracket skein module of \(S^3\) is
generated by the empty skein \cite[Theorem~2.3(a)]{Przytycki1999}, and the
class of \(x\cup y\) is
\(\langle x\cup y\rangle_{A_K}\) times that generator.  By
\eqref{trfb1odmscoc:eq-r1f}, its TQFT value is therefore
\[
 \mathcal D_K^{-1}\langle x\cup y\rangle_{A_K}.
\]
Multiplying the two scalar coefficients gives
\eqref{trfb1odmscoc:eq-q-pair}.  In particular the normalizing scalar is
the named element
\(\mathcal D_K^{-1}\in k_{p,K}\cap E_K^\times\), not an unspecified
unit.

For completeness, we now reconstruct the universal radical statement in
the present even-\(p=2K+4\) theory; compare
\cite[the universal construction following Proposition~1.1]{BHMV1995}.  If
\(u\in\ker(q^{\mathrm{univ}}_{K,d})\), then it pairs to zero with every
\(v\in\mathscr U^{\mathrm c}_{K,d}\), so it lies in the left radical of
\(\beta^{\mathrm{univ}}_{K,d}\).  Conversely, suppose \(u\) lies in
that radical.  The complementary map in
\eqref{trfb1odmscoc:eq-universal-maps} is surjective, so
\(q^{\mathrm{univ}}_{K,d}(u)\) evaluates to zero against every vector of
\(\mathcal V^{\mathrm c}_{K,d}\).  Nondegeneracy of the scalar-extended
TQFT duality pairing forces
\(q^{\mathrm{univ}}_{K,d}(u)=0\).  Hence
\[
 \ker(q^{\mathrm{univ}}_{K,d})
 =\operatorname{Rad}_{\mathrm{left}}(\beta^{\mathrm{univ}}_{K,d}).
\]
This is a purely universal-construction argument; no odd-prime lattice,
integrality, basis, or disconnected-surface theorem has entered it.

Now take \(n\in\mathscr N_{K,d}\).  For every complementary skein \(y\),
the closed bracket \(\langle n\cup y\rangle_{A_K}\) vanishes by the local
reduced trace identity for \(f_{L-1}\).  Equation
\eqref{trfb1odmscoc:eq-q-pair} therefore puts \(n\) in the universal
left radical, which is the kernel just proved.  This gives the first
inclusion in \eqref{trfb1odmscoc:eq-q-kernel-inclusions} and the
well-defined surjection \eqref{trfb1odmscoc:eq-q-factor}.
Indeed, \eqref{trfb1odmscoc:eq-skein-base-change} and right exactness of
scalar extension identify its source quotient explicitly as
\[
 \mathscr U_{K,d}/\mathscr N_{K,d}
 \cong E_K\otimes_{F_K}\mathcal S^{\mathrm{red}}_{K,d}
 =\mathcal M_{K,d}.
\]
The same local argument on the complementary side makes the bracket
descend to the two reduced quotients.

Finally let \(v\in\ker(\overline q_{K,d})\) and pair a representative
with every reduced complementary skein \(w\).  Equation
\eqref{trfb1odmscoc:eq-q-pair} and the nonzero scalar
\(\mathcal D_K^{-1}\) show that
\(\langle v,w\rangle_{\mathrm{red},E_K}\allowbreak=0\) for every \(w\).
The reduced complementary pairing is nondegenerate over \(F_K\), and
remains so after extension to \(E_K\).  Hence \(v=0\).  This proves the
second inclusion in \eqref{trfb1odmscoc:eq-q-kernel-inclusions}
independently of the first; no equality of dimensions has been used.
\end{proof}

\begin{proposition}[The comparison isomorphism at the old vertex]
\label{trfb1odmscoc:prop-q-iso}
The descended universal map is the isomorphism
\begin{equation}
 \boxed{\;
 Q_{K,d}:=\overline q_{K,d}:
 \mathcal M_{K,d}\xrightarrow{\ \sim\ }\mathcal V^+_{K,d}.
 \;}
\label{trfb1odmscoc:eq-q-iso}
\end{equation}
It is tied to the fixed low cap, old parameterization, coefficient
embedding, old weight-zero handlebody, old spine, and weight-zero
complementary testing handlebody.  For every source vertex and every
source edge, and for every later phase word, order word, and trace in
which the common state space occurs, the literal maps used are
\begin{equation}
 Q_{K,d}\quad\text{and}\quad Q_{K,d}^{-1};
\label{trfb1odmscoc:eq-global-q-choice}
\end{equation}
no vertex-indexed or route-indexed comparison map is introduced.
\end{proposition}

\begin{proof}
 The descended map is surjective by the quotient construction and injective
by the separately established complementary pairing.  Because its cap,
parameterization, coefficient embedding, spine, and testing handlebody are
all fixed at the old vertex, the same comparison map can be reused at every
source vertex and edge.  This is one fixed comparison, not a claim
of canonicity under changing those choices.

The map \(\overline q_{K,d}\) is surjective by
\eqref{trfb1odmscoc:eq-q-factor}.  Its kernel is zero by the second
inclusion in
\eqref{trfb1odmscoc:eq-q-kernel-inclusions}.  It is therefore the
isomorphism \eqref{trfb1odmscoc:eq-q-iso}, proving surjectivity and
injectivity by separate arguments.

Every object used to define this map was fixed at the old vertex and
depends on none of the vertex subsets.  The geometric cube theorem identifies every vertex
with the same abstract extended surface \((Y,\Lambda)\), so the codomain
is the same \(\mathcal V^+_{K,d}\) throughout.  Declaring
\eqref{trfb1odmscoc:eq-global-q-choice} to be the sole comparison map
therefore requires no compatibility or cancellation argument and creates
no new choice.  No canonicity under a change of cap, parameterization,
coefficient embedding, spine, or handlebody weight is asserted.
\end{proof}

%% file: P3/sections/03_strict_operators_phases_traces.tex
\section{Strict transport of cube edges, phases, and traces}
\label{trfb1odmscoc:sec-strict-operators-phases-traces}

The fixed comparison identifies the finite skein fibre with the TQFT state
space, so a geometric edge now acts on the skein fibre by conjugation.
Retaining the Walker integer records its central scalar, and retaining the
composition order lets the phase changes and forward/reverse traces obey the
same identities as their source cobordisms.

Fix all data of Sections~\ref{sec:standing-inputs} and
\ref{trfb1odmscoc:sec-root-reduced-crosswalk}.  In particular, \(K\geq1\),
\(d=g+k\geq3\), and every surface, Lagrangian, marking, cylinder, phase,
and completed trace is the corresponding fixed object in the supplied
geometric cube input.  Write

\[
 Q:=Q_{K,d}:\mathcal M_{K,d}\xrightarrow{\sim}\mathcal V^+_{K,d}
\]

for the single old-vertex comparison isomorphism of
Proposition~\ref{trfb1odmscoc:prop-q-iso}.  It is never replaced by a
vertex-dependent map.  Products of source cobordisms and of their images
are written right-factor first.  Every source equality used below is a
literal Walker equality supplied by the geometric input; none is inferred from a target
operator equality.

First fix the strict scalar-extended Walker representation and the one
comparison map that identifies the finite source fibre.  Next transport each
weight-zero slide edge, including its twist-word correction, without replacing
the geometric edge by a skein presentation.  Then add the completed endpoint
phases and their central weights and edge covariance.  Finally factor the
forward and reverse traces separately, since their high boundaries have
opposite categorical roles.  The arguments below follow this order:
strict functoriality first, supplied source equalities second, and matrix or
scalar consequences only after the typed transport is complete.

For an oriented product-framed simple closed curve \(\alpha\subset Y\), let
\(T_\alpha\) denote the positive (right) Dehn twist supported in its specified
one-holed-torus collar.  For a signed twist word
\(\mathfrak w=\alpha_1^{\varepsilon_1}\cdots
\alpha_q^{\varepsilon_q}\), write
\[
 \operatorname{Tw}(\mathfrak w)
 :=T_{\alpha_1}^{\varepsilon_1}\cdots
   T_{\alpha_q}^{\varepsilon_q}.
\]

\subsection{The strict scalar-extended Walker representation}

Let \(Z_K=E_K\otimes_{k_{p,K}}Z_p\).  Scalar extension preserves the
composition and identity axioms of the fixed-level extended TQFT, so for
composable extended cobordisms

\begin{equation}
 Z_K(M_2M_1)=Z_K(M_2)Z_K(M_1),
 \qquad
 Z_K(C_Y(\operatorname{id}_Y,0))=\operatorname{id}.
 \label{trfb1odmscoc:eq-strict-Z}
\end{equation}

The Walker weight of the composite on the left is already the
Maslov-corrected weight.  Thus this is a strict functor on extended
cobordisms, not the unextended projective mapping-class action.

\begin{proposition}[Strict representation in the fixed comparison model]
\label{trfb1odmscoc:prop-strict-representation}
For every high-surface extended cylinder \(G\), define

\begin{equation}
 \rho^Q_{K,d}(G):=Q^{-1}Z_K(G)Q.
 \label{trfb1odmscoc:eq-rhoQ-definition}
\end{equation}

Then

\begin{align}
 \rho^Q_{K,d}(G_2G_1)
 &=\rho^Q_{K,d}(G_2)\rho^Q_{K,d}(G_1),
 \label{trfb1odmscoc:eq-rhoQ-product}\\
 \rho^Q_{K,d}(G^{-1})
 &=\rho^Q_{K,d}(G)^{-1}.
 \label{trfb1odmscoc:eq-rhoQ-inverse}
\end{align}

If \(W_Y=C_Y(\operatorname{id}_Y,1)\), then for every \(n\in\mathbb Z\),

\begin{equation}
 \rho^Q_{K,d}(W_Y^nG)
 =\rho^Q_{K,d}(GW_Y^n)
 =\kappa_K^n\rho^Q_{K,d}(G).
 \label{trfb1odmscoc:eq-rhoQ-central}
\end{equation}

Finally, a supplied literal source equality

\begin{equation}
 G_r\cdots G_1=G'_q\cdots G'_1
 \label{trfb1odmscoc:eq-source-equality-template}
\end{equation}

implies the literal operator equality

\begin{equation}
 \rho^Q_{K,d}(G_r)\cdots\rho^Q_{K,d}(G_1)
 =\rho^Q_{K,d}(G'_q)\cdots\rho^Q_{K,d}(G'_1).
 \label{trfb1odmscoc:eq-one-way-shadow}
\end{equation}

There is no converse implication.
\end{proposition}

\begin{proof}
Strict functoriality preserves the composition of extended cobordisms.
When the fixed comparison map changes the source fibre, its adjacent inverse
factors cancel in each product.  The central cylinder records the weight
character, so this conjugation transports a supplied Walker equality with
its integer weight intact.

Insert \(QQ^{-1}=\operatorname{id}_{\mathcal V^+_{K,d}}\) between the
two factors in \eqref{trfb1odmscoc:eq-strict-Z}:

\[
 Q^{-1}Z_K(G_2G_1)Q
 =Q^{-1}Z_K(G_2)QQ^{-1}Z_K(G_1)Q.
\]

This proves \eqref{trfb1odmscoc:eq-rhoQ-product}.  Applying it to
\(G^{-1}G=GG^{-1}=C_Y(\operatorname{id}_Y,0)\) proves both sides of
\eqref{trfb1odmscoc:eq-rhoQ-inverse}.

Increasing the Walker weight by one multiplies \(Z_p\), and hence its
scalar extension, by \(\kappa_K\).  The same statement for arbitrary
positive and negative \(n\), together with centrality of \(W_Y\), gives
\eqref{trfb1odmscoc:eq-rhoQ-central}.  Repeated use of
\eqref{trfb1odmscoc:eq-rhoQ-product} on the two sides of the already
supplied equality \eqref{trfb1odmscoc:eq-source-equality-template}
proves \eqref{trfb1odmscoc:eq-one-way-shadow}.  This last argument only
applies a function to a source equality and therefore creates no
target-to-source inference.
\end{proof}

We use the right-twist convention of
\cite[Section~4, Theorem~4.2 and Definition~4.3; Section~11, Theorem~11.2]{GilmerMasbaum2013}.
For a word \(\mathfrak w\), its surgery link has the curve
\(\alpha_i\) with framing \(-\varepsilon_i\) relative to the surface,
ordered with \(\alpha_q\) nearest \(0\times Y\) and
\(\alpha_1\) nearest \(1\times Y\).  Cabling every component by
the source's \(\omega\) gives \(s(\mathfrak w)\).
The corrected link is formed in the source's Heegaard embedding,
with \(\Lambda\) the first handlebody disk kernel, by adjoining the
zero-framed unlink of pushed-off meridians in the complement.
Here \(L^0_\Lambda(\mathfrak w)\) denotes its linking matrix;
the source uses that notation for the framed link itself.

\begin{proposition}[Exact word-signature correction]
\label{trfb1odmscoc:prop-word-correction}
Let \(f\in\Gamma(Y)\), \(n\in\mathbb Z\), and let

\[
 \mathfrak w=\alpha_1^{\varepsilon_1}\cdots
 \alpha_q^{\varepsilon_q},
 \qquad \operatorname{Tw}(\mathfrak w)=f.
\]

For the prescribed surgery skein \(s(\mathfrak w)\) and corrected
linking-matrix signature

\[
 n^0_\Lambda(\mathfrak w)
 :=\operatorname{sign}\bigl(L^0_\Lambda(\mathfrak w)\bigr),
\]

one has

\begin{equation}
 Z_K(C_Y(f,n))
 =\kappa_K^{\,n-n^0_\Lambda(\mathfrak w)}
  Z_K(I\times Y,s(\mathfrak w)).
 \label{trfb1odmscoc:eq-word-correction}
\end{equation}

In particular,

\begin{equation}
 Z_K(C_Y(f,0))
 =\kappa_K^{-n^0_\Lambda(\mathfrak w)}
  Z_K(I\times Y,s(\mathfrak w)).
 \label{trfb1odmscoc:eq-weight-zero-word}
\end{equation}

The corrected expression is independent of the chosen Dehn-twist word.
\end{proposition}

\begin{proof}
 The twist word is used as a presentation of an already fixed extended
cylinder.  Surgery supplies its corrected Walker weight, and changing the
weight to the requested integer contributes the central character.  Word
independence follows only because both corrected expressions represent the
same typed extended cylinder, not because a bare skein word has been declared
canonical.

Gilmer--Masbaum's surgery and TQFT word formulas
\cite[Theorems~4.2 and~11.2, equation~(21)]{GilmerMasbaum2013} say that extended surgery on the
weight-zero identity cylinder along the framed link for \(\mathfrak w\)
produces \(C_Y(f,n^0_\Lambda(\mathfrak w))\).  The surgery axiom therefore
identifies the bare surgery operator with
\[
 Z_K(C_Y(f,n^0_\Lambda(\mathfrak w))).
\]
Changing that Walker weight to
\(n\) multiplies by
\(\kappa_K^{n-n^0_\Lambda(\mathfrak w)}\), which proves
\eqref{trfb1odmscoc:eq-word-correction}.  Setting \(n=0\) gives
\eqref{trfb1odmscoc:eq-weight-zero-word}; the minus sign is forced by
the direction of the weight change.  If two words represent \(f\), both
corrected expressions equal the same already typed extended cylinder
\(C_Y(f,n)\), so word independence is a consequence rather than a bare
skein relation.
\end{proof}

\subsection{Weight-zero slide edges}

For \(A\subseteq[s]\) and \(a\notin A\), set

\begin{equation}
 T^K_{a\mid A}
 :=\rho^Q_{K,d}(H_{a\mid A})
 =Q^{-1}Z_K(C_Y(h_{a\mid A},0))Q.
 \label{trfb1odmscoc:eq-edge-definition}
\end{equation}

\begin{proposition}[Typed edge inverse and word formula]
\label{trfb1odmscoc:prop-edge-operator}
Every \(T^K_{a\mid A}\) is an \(E_K\)-linear automorphism of
\(\mathcal M_{K,d}\), with

\begin{equation}
 (T^K_{a\mid A})^{-1}
 =Q^{-1}Z_K(C_Y(h_{a\mid A}^{-1},0))Q.
 \label{trfb1odmscoc:eq-edge-inverse}
\end{equation}

For every Dehn-twist word \(\mathfrak w_{a\mid A}\) representing
\(h_{a\mid A}\),

\begin{equation}
 T^K_{a\mid A}
 =Q^{-1}\!\left(
   \kappa_K^{-n^0_\Lambda(\mathfrak w_{a\mid A})}
   Z_K(I\times Y,s(\mathfrak w_{a\mid A}))
  \right)Q.
 \label{trfb1odmscoc:eq-edge-word}
\end{equation}
\end{proposition}

\begin{proof}
 Invertibility is established in the source category first: each product with
the proposed inverse has identity underlying map and zero Maslov correction because the
edge preserves the declared Lagrangian in both directions.  The twist-word
formula is then just the one-way word correction conjugated by the same old
comparison map, so it does not introduce a new edge or a new comparison map.

The geometric cube theorem supplies both
\((h_{a\mid A})_*\Lambda=\Lambda\) and
\((h_{a\mid A}^{-1})_*\Lambda=\Lambda\).  Consequently both products of
the proposed inverse cylinder with \(H_{a\mid A}\) have underlying map
the identity, and every Lagrangian in the ordered Walker seam is
\(\Lambda\).  Their correction is therefore
\(\mu_Y(\Lambda,\Lambda,\Lambda)=0\), so

\[
 C_Y(h_{a\mid A}^{-1},0)C_Y(h_{a\mid A},0)
 =C_Y(\operatorname{id}_Y,0)
 =C_Y(h_{a\mid A},0)C_Y(h_{a\mid A}^{-1},0).
\]

Apply \eqref{trfb1odmscoc:eq-rhoQ-inverse} to obtain
\eqref{trfb1odmscoc:eq-edge-inverse}.  Equation
\eqref{trfb1odmscoc:eq-edge-word} is
\eqref{trfb1odmscoc:eq-weight-zero-word} conjugated by the one fixed
map \(Q\).  It computes the image of the already constructed geometric
edge; it does not manufacture a slide from a skein word.
\end{proof}

\subsection{Completed endpoint phases}

At each completed vertex \(A\subseteq[s]\), let
\(\bar m_t^A,\bar\ell_t^A\) be the actual oriented product-framed row on
\(\partial_+(W,\mathfrak C_A)\), and let
\[
 m_t^A:=p_A(\bar m_t^A),\qquad
 \ell_t^A:=p_A(\bar\ell_t^A)\subset Y
\]
be its oriented counterpart in the fixed abstract surface, with its actual
one-holed-torus support collar.  For \(t\in[k]\) and \(u\in\mathbb Z\), retain
the geometric input definitions

\[
 \sigma_{t,A}=T_{m_t^A}T_{\ell_t^A}T_{m_t^A},
 \qquad
 \Theta_{t,A}(u)=C_Y(\sigma_{t,A},u),
\]

and define

\begin{equation}
 P^K_{t,A}(u):=\rho^Q_{K,d}(\Theta_{t,A}(u)).
 \label{trfb1odmscoc:eq-elementary-phase}
\end{equation}

Fix \(\mathbf u^+,\mathbf u^-\in\mathbb Z^k\).  For
\(\epsilon\in\{0,1\}^k\), let
\(I_\epsilon=\{t:\epsilon_t=1\}\) and
\(U^+(\epsilon)=\sum_{t\in I_\epsilon}u_t^+\).  If
\(\varrho=(\varrho_1,\ldots,\varrho_q)\) orders \(I_\epsilon\), put

\begin{equation}
 P^K_{A,\varrho}(\epsilon,\mathbf u^+)
 :=P^K_{\varrho_q,A}(u^+_{\varrho_q})\cdots
   P^K_{\varrho_1,A}(u^+_{\varrho_1}).
 \label{trfb1odmscoc:eq-ordered-phase-word}
\end{equation}

The corresponding common source data are

\begin{equation}
 \sigma_A^\epsilon:=\prod_{t\in I_\epsilon}\sigma_{t,A},
 \qquad
 S_A^\epsilon(\mathbf u^+)
 :=C_Y(\sigma_A^\epsilon,U^+(\epsilon)),
 \label{trfb1odmscoc:eq-common-source-phase}
\end{equation}

where the mapping-class product is the supplied
order-independent product.  For the reverse assignment, set
\(I_\eta=\{t:\eta_t=1\}\),
\(U^-(\eta)=\sum_{t\in I_\eta}u_t^-\), and define
\(S_A^\eta(\mathbf u^-)\) by the identical construction.

\begin{proposition}[Common phase, central weight, and edge conjugacy]
\label{trfb1odmscoc:prop-phases}
For every ordering \(\varrho\),

\begin{equation}
 P^K_{A,\varrho}(\epsilon,\mathbf u^+)
 =P^K_A(\epsilon,\mathbf u^+)
 :=\rho^Q_{K,d}(S_A^\epsilon(\mathbf u^+)).
 \label{trfb1odmscoc:eq-common-phase}
\end{equation}

This is the identity when \(I_\epsilon=\varnothing\).  For arbitrary
integer weights,

\begin{align}
 P^K_{t,A}(u)&=\kappa_K^uP^K_{t,A}(0),
 \label{trfb1odmscoc:eq-elementary-phase-weight}\\
 P^K_A(\epsilon,\mathbf u^+)
 &=\kappa_K^{U^+(\epsilon)}P^K_A(\epsilon,\mathbf0).
 \label{trfb1odmscoc:eq-common-phase-weight}
\end{align}

If \(A'=A\cup\{a\}\), then

\begin{equation}
 T^K_{a\mid A}P^K_A(\epsilon,\mathbf u^+)
 =P^K_{A'}(\epsilon,\mathbf u^+)T^K_{a\mid A}.
 \label{trfb1odmscoc:eq-phase-conjugacy}
\end{equation}

The same statements hold for the reverse assignment
\(\eta\in\{0,1\}^k\) and weights \(\mathbf u^-\).
\end{proposition}

\paragraph{Transporting phase data.}
Phase transport has two independent parts.  Source-level disjoint support
gives a common ordered cylinder and source-level covariance moves that cylinder
across an edge; the strict representation then transports both facts to the
finite fibre.  Central weights are added through the one central cylinder, so
the labels on the phase parameters remain visible throughout the argument.

\begin{proof}
The geometric cube theorem first supplies, at the source, the literal equality between every
ordered product of the cylinders \(\Theta_{t,A}(u_t^+)\) and the common
cylinder

\[
 S_A^\epsilon(\mathbf u^+)
 =C_Y(\sigma_A^\epsilon,U^+(\epsilon)).
\]

Apply the one-way shadow
\eqref{trfb1odmscoc:eq-one-way-shadow}; this proves
\eqref{trfb1odmscoc:eq-common-phase} while keeping each label \(t\)
attached to its integer \(u_t^+\).  The empty source word is the Walker
identity, so its image is the identity.

The source cylinders satisfy
\[
 \Theta_{t,A}(u)=W_Y^u\Theta_{t,A}(0),
 \qquad
 S_A^\epsilon(\mathbf u^+)
 =W_Y^{U^+(\epsilon)}S_A^\epsilon(\mathbf0).
\]
Equation \eqref{trfb1odmscoc:eq-rhoQ-central} proves
\eqref{trfb1odmscoc:eq-elementary-phase-weight} and
\eqref{trfb1odmscoc:eq-common-phase-weight}, including negative and zero
weights.

Finally the geometric cube theorem supplies the literal Walker equality

\[
 H_{a\mid A}S_A^\epsilon(\mathbf u^+)
 =S_{A'}^\epsilon(\mathbf u^+)H_{a\mid A}.
\]

Its image under the same \(Q\) on every factor is exactly
\eqref{trfb1odmscoc:eq-phase-conjugacy}.  The reverse phase statement is
identical after replacing \((\epsilon,\mathbf u^+)\) by
\((\eta,\mathbf u^-)\).
\end{proof}

\subsection{Forward and reverse trace maps}

For label-indexed vectors \(\mathbf c,\mathbf r\in\mathbb Z^k\), write

\[
 c_\Sigma=\sum_{t=1}^kc_t,
 \qquad
 r_\Sigma=\sum_{t=1}^kr_t.
\]

For the supplied completed source cobordisms
\(J_A^\epsilon(\mathbf c,\mathbf u^+):X\to Y\) and\linebreak[4]
\(R_A^\eta(\mathbf r,\mathbf u^-):Y\to X\), define

\begin{align}
 \mathsf J^K_A(\epsilon;\mathbf c,\mathbf u^+)
 &:=Q^{-1}Z_K(J_A^\epsilon(\mathbf c,\mathbf u^+)):
 \mathcal V^-_{K,g}\longrightarrow\mathcal M_{K,d},
 \label{trfb1odmscoc:eq-J-definition}\\
 \mathsf R^K_A(\eta;\mathbf r,\mathbf u^-)
 &:=Z_K(R_A^\eta(\mathbf r,\mathbf u^-))Q:
 \mathcal M_{K,d}\longrightarrow\mathcal V^-_{K,g}.
 \label{trfb1odmscoc:eq-R-definition}
\end{align}

\begin{proposition}[Phase factorization, weights, and both covariances]
\label{trfb1odmscoc:prop-trace-maps}
The completed maps factor as

\begin{align}
 \mathsf J^K_A(\epsilon;\mathbf c,\mathbf u^+)
 &=P^K_A(\epsilon,\mathbf u^+)
   \mathsf J^K_A(\mathbf0;\mathbf c,\mathbf0),
 \label{trfb1odmscoc:eq-J-phase-factor}\\
 \mathsf R^K_A(\eta;\mathbf r,\mathbf u^-)
 &=\mathsf R^K_A(\mathbf0;\mathbf r,\mathbf0)
   P^K_A(\eta,\mathbf u^-).
 \label{trfb1odmscoc:eq-R-phase-factor}
\end{align}

Their exact central-weight dependence is

\begin{align}
 \mathsf J^K_A(\epsilon;\mathbf c,\mathbf u^+)
 &=\kappa_K^{c_\Sigma+U^+(\epsilon)}
   \mathsf J^K_A(\epsilon;\mathbf0,\mathbf0),
 \label{trfb1odmscoc:eq-J-weight}\\
 \mathsf R^K_A(\eta;\mathbf r,\mathbf u^-)
 &=\kappa_K^{r_\Sigma+U^-(\eta)}
   \mathsf R^K_A(\eta;\mathbf0,\mathbf0).
 \label{trfb1odmscoc:eq-R-weight}
\end{align}

Here only the integer weights are zeroed on the right; the phase
assignment remains fixed.  If \(A'=A\cup\{a\}\), then

\begin{align}
 T^K_{a\mid A}\,
 \mathsf J^K_A(\epsilon;\mathbf c,\mathbf u^+)
 &=\mathsf J^K_{A'}(\epsilon;\mathbf c,\mathbf u^+),
 \label{trfb1odmscoc:eq-J-covariance}\\
 \mathsf R^K_{A'}(\eta;\mathbf r,\mathbf u^-)
 T^K_{a\mid A}
 &=\mathsf R^K_A(\eta;\mathbf r,\mathbf u^-).
 \label{trfb1odmscoc:eq-R-covariance}
\end{align}
\end{proposition}

\paragraph{Forward and reverse traces.}
The forward and reverse traces are factored separately because their high
boundary has opposite categorical roles.  Strict functoriality supplies the
two factorizations, the central character supplies their exact weights, and
the already established phase and edge covariances supply the two transport
identities.  No identification of the forward and reverse maps is made.

\begin{proof}
The supplied endpoint definitions are literal source factorizations

\[
 J_A^\epsilon(\mathbf c,\mathbf u^+)
 =S_A^\epsilon(\mathbf u^+)
  J_A^{\mathbf0}(\mathbf c,\mathbf0),
\]

and

\[
 R_A^\eta(\mathbf r,\mathbf u^-)
 =R_A^{\mathbf0}(\mathbf r,\mathbf0)
  S_A^\eta(\mathbf u^-).
\]

Apply strict functoriality and insert \(QQ^{-1}\) on the high side.
The resulting two typed compositions are precisely
\eqref{trfb1odmscoc:eq-J-phase-factor} and
\eqref{trfb1odmscoc:eq-R-phase-factor}.  Notice that their orders differ
because the high boundary is the target of \(J\) but the source of \(R\).

The geometric cube theorem also identifies the completed forward and reverse weights as
\(c_\Sigma+U^+(\epsilon)\) and \(r_\Sigma+U^-(\eta)\), respectively, relative to the
same phase assignments with every integer weight zero.  Applying the
central character \eqref{trfb1odmscoc:eq-rhoQ-central} on the high side,
or equivalently the fixed-level weight axiom before inserting \(Q\), gives
\eqref{trfb1odmscoc:eq-J-weight} and
\eqref{trfb1odmscoc:eq-R-weight}.

For covariance, the supplied source equalities are independently typed as

\[
 H_{a\mid A}J_A^\epsilon(\mathbf c,\mathbf u^+)
 =J_{A'}^\epsilon(\mathbf c,\mathbf u^+):X\longrightarrow Y,
\]

and

\[
 R_{A'}^\eta(\mathbf r,\mathbf u^-)
 H_{a\mid A}
 =R_A^\eta(\mathbf r,\mathbf u^-):Y\longrightarrow X.
\]

For the first, apply \(Q^{-1}Z_K(-)\) and insert \(QQ^{-1}\) between the
two source factors.  For the second, apply \(Z_K(-)Q\) and make the same
insertion.  These calculations give
\eqref{trfb1odmscoc:eq-J-covariance} and
\eqref{trfb1odmscoc:eq-R-covariance} separately.  No adjoint, dagger, or
unitarity statement connects the two arguments.
\end{proof}

The results of this section establish strict functoriality, the corrected
word formula, the edge and phase operators, and the two trace families.
They use the old comparison map only through
Proposition~\ref{trfb1odmscoc:prop-q-iso}; they do not prove a source
relation, introduce a slid-vertex basis, construct a low-side gauge, or
assert any finite-level dagger structure.

%% file: P3/sections/04_squares_order_matrices.tex
\section{Cube squares, order independence, and finite matrices}
\label{trfb1odmscoc:sec-squares-order-matrices-scope}

The supplied geometric square is already an equality of Walker cobordisms.
Transporting it through the strict functor and the same comparison map at
every vertex gives an operator square.  Finite matrix identities then record
that square in chosen coordinates.

All notation and conventions are those of
Sections~\ref{trfb1odmscoc:sec-strict-operators-phases-traces} and the
standing assumptions.  In particular, every operator is formed with
the one map \(Q_{K,d}\), every source product and target product is written
right-factor first, and source topology always precedes its operator
image.

Here \(H_{a\mid A}=C(h_{a\mid A},0)\) is the marked source handleslide
cylinder, while \(T^K_{a\mid A}\) is its image on the fixed-level operator
fibre.  The set tag \(A\) belongs to both symbols: it records the source
vertex of the geometric edge before that edge is transported to an operator.

First transport each literal geometric square through the one fixed
comparison map and strict finite-level functor.  Then use the resulting
operator squares to compare adjacent orders, keeping the intermediate-set
tag attached to every factor.  The forward and reverse trace families are
telescoped only after that order-independence step.  Finally choose bases to
record the established operator identities as finite square and rectangular
matrices.  Thus the matrix formulas are coordinates on fixed-level
transport, not a new source of coherence or a comparison between levels.

\subsection{Literal operator squares}

\begin{proposition}[Every disjoint source face has a literal image]
\label{trfb1odmscoc:prop-operator-squares}
Let \(A\subseteq[s]\) and let \(a,b\notin A\) be distinct.  Then

\begin{equation}
 T^K_{b\mid A\cup\{a\}}T^K_{a\mid A}
 =T^K_{a\mid A\cup\{b\}}T^K_{b\mid A}
 \label{trfb1odmscoc:eq-operator-square}
\end{equation}

as a literal equality in
\(\operatorname{End}_{E_K}(\mathcal M_{K,d})\).
\end{proposition}

\begin{proof}
The geometric cube theorem supplies the Walker equality

\begin{equation}
 H_{b\mid A\cup\{a\}}H_{a\mid A}
 =H_{a\mid A\cup\{b\}}H_{b\mid A}.
 \label{trfb1odmscoc:eq-source-square}
\end{equation}

Every cylinder in \eqref{trfb1odmscoc:eq-source-square} has geometric
weight zero, and the source seam calculation shows that both composites
also have weight zero.  Apply
\eqref{trfb1odmscoc:eq-one-way-shadow} and the edge definition
\eqref{trfb1odmscoc:eq-edge-definition}; the result is exactly
\eqref{trfb1odmscoc:eq-operator-square}.  No matrix or operator equality
is used in the source direction.
\end{proof}

\paragraph{Smallest square.}
The first nontrivial instance has \(s=2\), \(A=\varnothing\), and
\(a=1,b=2\).  Its four vertices are
\(\varnothing,\{1\},\{2\},\{1,2\}\), and the proposition says that the two
routes from \(\varnothing\) to \(\{1,2\}\) give the same operator:
\(T^K_{2\mid\{1\}}T^K_{1\mid\varnothing}
=T^K_{1\mid\{2\}}T^K_{2\mid\varnothing}\).
This is the smallest picture in which the intermediate-set tag matters.  It
also shows what the fixed comparison map accomplishes: all four edge maps
act on the same finite fibre \(\mathcal M_{K,d}\), so the equality is obtained
before any basis is chosen.  The finite matrix statement below is only the
coordinate form of this already established operator square.

\subsection{Order independence and equality-only Coxeter closure}
\leavevmode\par\nobreak

For \(\pi=(\pi_1,\ldots,\pi_s)\in S_s\), set

\begin{equation}
 A_q^\pi:=\{\pi_1,\ldots,\pi_q\},
 \qquad A_0^\pi:=\varnothing,
 \label{trfb1odmscoc:eq-order-tags}
\end{equation}

and define

\begin{equation}
 T^K_\pi
 :=T^K_{\pi_s\mid A_{s-1}^\pi}\cdots
   T^K_{\pi_1\mid\varnothing}.
 \label{trfb1odmscoc:eq-order-product}
\end{equation}

The set tag records slides already applied to the right of the indicated
factor.

\begin{proposition}[Finite order closure]
\label{trfb1odmscoc:prop-order-closure}
For every \(\pi\in S_s\),

\begin{equation}
 T^K_\pi=T^K_{[s]}
 :=\rho^Q_{K,d}(H_{[s]}).
 \label{trfb1odmscoc:eq-common-order-operator}
\end{equation}

Adjacent applications of
\eqref{trfb1odmscoc:eq-operator-square} give equality replacements
\(\tau_t\), and these replacements close around

\begin{equation}
 \tau_t^2=1,
 \qquad
 \tau_t\tau_u=\tau_u\tau_t\quad(|t-u|>1),
 \qquad
 \tau_t\tau_{t+1}\tau_t
 =\tau_{t+1}\tau_t\tau_{t+1}.
 \label{trfb1odmscoc:eq-equality-coxeter}
\end{equation}

The first two families use \(1\leq t,u\leq s-1\); the third uses
\(1\leq t\leq s-2\).  These are equalities between replacement paths,
not operators and not an action of \(S_s\).
\end{proposition}

\begin{proof}
The geometric cube theorem proves, for each \(\pi\), the literal source identity

\[
 H_{\pi_s\mid A_{s-1}^\pi}\cdots
 H_{\pi_1\mid\varnothing}=H_{[s]}.
\]

Apply the strict representation and use
\eqref{trfb1odmscoc:eq-order-product}.  This proves
\eqref{trfb1odmscoc:eq-common-order-operator} directly, including the
fact that every product has total Walker weight zero.

An adjacent transposition changes precisely the two factors spanning one
square at the correct intermediate set tag; Proposition
\ref{trfb1odmscoc:prop-operator-squares} replaces those two factors by
the other side.  Repeating the same equality replacement returns to the
original word, which gives the first family in
\eqref{trfb1odmscoc:eq-equality-coxeter}.  Replacements in disjoint word
positions commute, giving the second family.  The two length-three
replacement paths in the last family have the same final order word;
each intermediate word equals \(T^K_{[s]}\) by
\eqref{trfb1odmscoc:eq-common-order-operator}, so the two paths close.
This proves equality-only closure without assigning a linear map to any
\(\tau_t\).  When \(s=1\), no index range is nonempty.  When \(s=2\),
only the involution range is nonempty.
\end{proof}

\subsection{Forward and reverse telescoping}

\begin{proposition}[All-phase and all-weight telescoping]
\label{trfb1odmscoc:prop-telescoping}
For every phase assignment, every integer base-weight vector, and every
integer phase-weight vector,

\begin{align}
 T^K_{[s]}\,
 \mathsf J^K_\varnothing(\epsilon;\mathbf c,\mathbf u^+)
 &=\mathsf J^K_{[s]}(\epsilon;\mathbf c,\mathbf u^+),
 \label{trfb1odmscoc:eq-forward-telescope}\\
 \mathsf R^K_{[s]}(\eta;\mathbf r,\mathbf u^-)
 T^K_{[s]}
 &=\mathsf R^K_\varnothing(\eta;\mathbf r,\mathbf u^-).
 \label{trfb1odmscoc:eq-reverse-telescope}
\end{align}
\end{proposition}

\begin{proof}
Fix an order \(\pi\).  Iterating
\eqref{trfb1odmscoc:eq-J-covariance} in chronological order gives, for
every \(1\leq q\leq s\),

\[
 T^K_{\pi_q\mid A_{q-1}^\pi}\cdots
 T^K_{\pi_1\mid\varnothing}
 \mathsf J^K_\varnothing(\epsilon;\mathbf c,\mathbf u^+)
 =\mathsf J^K_{A_q^\pi}(\epsilon;\mathbf c,\mathbf u^+).
\]

At \(q=s\), the operator product is \(T^K_\pi=T^K_{[s]}\) and
\(A_s^\pi=[s]\), proving
\eqref{trfb1odmscoc:eq-forward-telescope}.  Starting at the terminal
vertex and iterating \eqref{trfb1odmscoc:eq-R-covariance} from the left
instead gives

\[
 \mathsf R^K_{A_s^\pi}(\eta;\mathbf r,\mathbf u^-)
 T^K_{\pi_s\mid A_{s-1}^\pi}\cdots
 T^K_{\pi_1\mid\varnothing}
 =\mathsf R^K_\varnothing(\eta;\mathbf r,\mathbf u^-),
\]

which is \eqref{trfb1odmscoc:eq-reverse-telescope}.  The argument never
changes a phase assignment or any integer weight, so it includes empty
phase words, zero weights, and arbitrary negative weights.  Their scalar
content remains exactly \eqref{trfb1odmscoc:eq-J-weight} and
\eqref{trfb1odmscoc:eq-R-weight}.
\end{proof}

\subsection{Fibrewise finite matrices}

At this point the operator identities have already been proved on the fixed
finite-level fibres.  Choosing the old-spine basis now produces square arrays
for endomorphisms and rectangular arrays for the forward and reverse maps
between the low and high fibres.  These matrices record the transported
relations in coordinates; they do not define the comparison map, remove its
choice dependence, or introduce a comparison between different levels.

\paragraph{An exact \(K=1\) matrix.}
The central weight-one cylinder gives a small-level check with no unspecified
entries.  At \(K=1\), the normalization in
\cref{trfb1odmscoc:prop-root} has
\[
 \kappa_1=\exp(\pi i/4)=\zeta_8.
\]
Hence, in any ordered old-spine basis \(\mathcal B_{1,d}\),
\[
 \bigl[\rho^Q_{1,d}(W_Y)\bigr]_{\mathcal B_{1,d}}
 =\zeta_8 I_{r_{1,d}},
 \qquad r_{1,d}=\dim_{E_1}\mathcal M_{1,d}.
\]
This exact scalar matrix is already enough to expose the coefficient-field
issue: \(\kappa_1\notin F_1\), so the matrix belongs naturally over \(E_1\),
not uniformly over the raw field \(F_1\).  It is a normalization example, not
a computation of a handleslide-edge matrix.

\begin{proposition}[Fixed-level matrix realization]
\label{trfb1odmscoc:prop-matrices}
Order the finite old-spine basis \(\mathcal B_{K,d}\).  For
\(\epsilon,\eta\in\{0,1\}^k\) and
\(\mathbf u^+,\mathbf u^-\in\mathbb Z^k\), every edge, phase, and
total-order operator has a finite matrix over \(E_K\):

\begin{equation}
 [T^K_{a\mid A}]_{\mathcal B_{K,d}},
 \qquad
 [P^K_A(\epsilon,\mathbf u^+)]_{\mathcal B_{K,d}},
 \qquad
 [P^K_A(\eta,\mathbf u^-)]_{\mathcal B_{K,d}},
 \qquad
 [T^K_{[s]}]_{\mathcal B_{K,d}}.
 \label{trfb1odmscoc:eq-high-matrices}
\end{equation}

After Proposition~\ref{trfb1odmscoc:prop-low-fin} has established
\(\dim_{E_K}\mathcal V^-_{K,g}<\infty\), choose any basis of the low
module.  The maps \(\mathsf J^K_A\) and \(\mathsf R^K_A\) then have finite
rectangular matrices.  In these bases, every equality proved above remains
a literal matrix equality.
\end{proposition}

\begin{proof}
The reduced spine basis is finite by
Proposition~\ref{trfb1odmscoc:prop-cap-red}, and every high operator is an
\(E_K\)-linear endomorphism of its span.  This proves
\eqref{trfb1odmscoc:eq-high-matrices}.  The separate quotient-first
argument in Proposition~\ref{trfb1odmscoc:prop-low-fin} proves low
finiteness before a low basis is chosen, so the forward and reverse maps
have finite rectangular coordinate arrays afterward.  Passing an already
proved equality to coordinates preserves equality.  A change of the high
basis simultaneously conjugates all high endomorphisms and gives the
corresponding one-sided base change for the rectangular maps.  Nothing in
this argument relates different values of \(K\).
\end{proof}

\subsection{Main theorem}

The theorem below is the algebraic payoff of keeping one comparison
isomorphism in view.
The geometric cube has already supplied literal Walker equalities; the
remaining task is to show that the same normalized map carries every vertex
to the same finite-level fibre.  Once that is done, squares, route products,
and telescoping identities survive as literal operator equalities rather than
only as projective or basis-dependent statements.

Reusing the same comparison map lets its inverse cancel between successive
edge images.  Strict functoriality therefore carries each geometric
two-face to an operator square, and adjacent replacements give finite order
independence.  The endpoint covariance identities then make the phase-weight
traces telescope.  Bases are chosen afterward to express these operator
identities as finite square and rectangular matrix identities at the fixed
level.

\begin{theorem}[Fixed-level disjoint-cube operator transport]
\label{trfb1odmscoc:thm-T0}
Uniformly for every datum quantified in the standing assumptions, the following
nine statements hold.

\begin{enumerate}
\item The root, coefficient-ring, field, rank, anomaly, involution, and
  weight-zero \(S^3\) identities hold, including the exact positive
  square-root branch and the \(K=1\) obstruction to the raw field.
\item The weight-zero old handlebody, its complementary pairing witness,
  the finite reduced old fibre, its admissible spine basis, and the old
  disk kernel are as constructed in
  Section~\ref{trfb1odmscoc:sec-root-reduced-crosswalk}; the low module is
  finite by Proposition~\ref{trfb1odmscoc:prop-low-fin}.
\item The universal map factors through the reduced quotient, its pairing
  is exactly \(\mathcal D_K^{-1}\) times the reduced complementary pairing,
  both kernel inclusions hold, and the result is the single isomorphism
  \(Q_{K,d}\) used at every vertex.
\item Equations \eqref{trfb1odmscoc:eq-rhoQ-product}--
  \eqref{trfb1odmscoc:eq-one-way-shadow} and
  \eqref{trfb1odmscoc:eq-word-correction}--
  \eqref{trfb1odmscoc:eq-weight-zero-word} give the strict corrected
  extended functor with its central character.
\item Equations \eqref{trfb1odmscoc:eq-edge-definition}--
  \eqref{trfb1odmscoc:eq-edge-word} and
  \eqref{trfb1odmscoc:eq-common-phase}--
  \eqref{trfb1odmscoc:eq-phase-conjugacy} give every edge, its exact
  inverse, all completed phases, their labelled orders, and their weights.
\item Equations \eqref{trfb1odmscoc:eq-J-definition}--
  \eqref{trfb1odmscoc:eq-R-covariance} give both independently typed
  forward and reverse families, phase factorizations, total-weight
  scalars, and covariances.
\item Every supplied disjoint source face has the literal operator square
  \eqref{trfb1odmscoc:eq-operator-square}, only in the source-to-target
  direction.
\item Equations \eqref{trfb1odmscoc:eq-common-order-operator}--
  \eqref{trfb1odmscoc:eq-reverse-telescope} give finite order
  independence, equality-only Coxeter closure with the exact vacuities,
  and forward/reverse telescoping for all phases and weights.
\item Proposition~\ref{trfb1odmscoc:prop-matrices} gives only the claimed
  fixed-\(K\), \(E_K\)-linear finite matrices and no cross-level, refined,
  topological, or closed-manifold promotion.
\end{enumerate}
\end{theorem}

\begin{proof}
Item one is Proposition~\ref{trfb1odmscoc:prop-root}.
Item two combines Propositions~\ref{trfb1odmscoc:prop-cap-red} and
\ref{trfb1odmscoc:prop-low-fin}; item three combines
Propositions~\ref{trfb1odmscoc:prop-q-pair} and
\ref{trfb1odmscoc:prop-q-iso}.  Items four through six are
Propositions~\ref{trfb1odmscoc:prop-strict-representation},
\ref{trfb1odmscoc:prop-word-correction},
\ref{trfb1odmscoc:prop-edge-operator},
\ref{trfb1odmscoc:prop-phases}, and
\ref{trfb1odmscoc:prop-trace-maps}.  The last three items are
Propositions~\ref{trfb1odmscoc:prop-operator-squares},
\ref{trfb1odmscoc:prop-order-closure},
\ref{trfb1odmscoc:prop-telescoping}, and
\ref{trfb1odmscoc:prop-matrices}.  Every use of the geometric cube theorem
in those proofs applies a supplied source equality; every target
conclusion is then obtained by the strict fixed-level functor.
\end{proof}

\subsection{Boundary of the cube-branch theorem}

Theorem~\ref{trfb1odmscoc:thm-T0} includes the degenerate edge cases
needed for a uniform statement: \(K=1\), genus \(g=1\), one or two active
slides, spectator handles, empty phase words, and arbitrary integral
Walker weights.  The theorem is nevertheless deliberately fixed-level
and choice-dependent.  More precisely:

\begin{itemize}
\item it is proved at one level \(K\) and supplies no comparison between
  different levels;
\item every operator uses one fixed comparison map \(Q_{K,d}\), with no claim
  that another admissible comparison map gives the identical matrix;
\item the source relations are the supplied relations among disjoint
  slide directions; source equality implies operator equality, but no
  converse is asserted;
\item the five overlapping directions of the pentagon with complete markings
  in Section~\ref{sec:complete-pentagon} are not instances of these
  disjoint directions; and
\item no Cerf-completeness, stabilization, closed-manifold invariance,
  refined theory, WRT--Habiro comparison, or \(\widehat Z\) statement is
  deduced here.
\end{itemize}

%% file: P3/sections/05_pentagon_operator_image.tex
\section{The geometric pentagon input and its fixed-level operator image}
\label{sec:complete-pentagon}

The pentagon reuses three handles along routes of different lengths, so it
requires a geometric input separate from the disjoint cube.  We start from
one selected pentagon with complete markings and transport it using the
already proved root normalization, comparison construction, and strict
functoriality.  The geometric relation and its operator image retain their
separate owners.

\paragraph{From the geometric pentagon to its operator image.}
The construction has four stages.  First, the selected geometric witness is
placed on one extended surface with one common Lagrangian, so the two routes
are literal Walker composites.  Second, a comparison core is built once at
vertex zero from the cap, handlebody, pairing, and spine data.  Third, the same
core transports all five edge cylinders, allowing the intermediate comparison
maps to cancel along both routes.  Finally, changing the auxiliary core is
handled by a typed intertwiner rather than by identifying the resulting
coordinate matrices.  The operator pentagon is therefore a transported
geometric relation, not a new relation reconstructed from matrices.

The route notation remains fixed throughout the section.  The short source
route is \(H_{B\star}H_{0B}\), and the long source route is
\(H_{AC\star}H_{AAC}H_{0A}\), with the right factor applied first.  Their
operator images use the same edge names with \(T^K\) in place of \(H\).
This parallel notation is the type check connecting the geometric pentagon
to its transported coherence relation.

\subsection{The selected geometric input}

Fix \(K\geq1\) and the root and coefficient data of
Proposition~\ref{trfb1odmscoc:prop-root}.  Fix a tuple
\begin{equation}
 \mathcal T=(g,N,W:X\to Y_{\mathrm{geom}},i,j,\ell,
 \mathfrak C_{\mathrm{ext}},\lambda_g,\mathcal L_{ij\ell}),
 \label{eq:pentagon-tuple}
\end{equation}
where \(X\) is a closed oriented surface of genus \(g\geq1\), and \(W\) is
the compact oriented compression body obtained from \(X\times[0,1]\) by
attaching \(N\geq3\) ordered product \(1\)-handles at the top.  The indices
\(i,j,\ell\in\{1,\ldots,N\}\) are pairwise distinct;
\(\mathfrak C_{\mathrm{ext}}\) is the fixed ordered exterior completed row,
including the common exterior parameterization and old-summand
identification; \(\lambda_g\subset H_1(X;\mathbb Q)\) is its rational old
disk-kernel Lagrangian; and \(\mathcal L_{ij\ell}\) is a supplied fully
protected standard three-handle sector.  The symbol \(\ell\) avoids a
collision with the ordinary handle-count symbol \(k\).  Choose one
five-vertex witness in its
vertex-first order and set \(d=g+N\geq4\).  Its vertex and edge sets are
\begin{equation}
 V_5=\{0,B,A,AC,\star\},\qquad
 E_5=\{0B,B\star,0A,AAC,AC\star\}.
 \label{eq:pentagon-edges}
\end{equation}
The selected witness supplies, for every \(v\in V_5\), a complete marking
\(\mathfrak C_v\) on the same compression body \(W\) and an
orientation-preserving parameterization
\(p_v:\partial_+W\to Y\) onto one fixed oriented surface
\(Y=\Sigma_d^{\mathrm{out}}\).  The exterior marking identifies the old
summand \(\lambda_g^Y\subset H_1(Y;\mathbb Q)\) and the ordered product-handle
meridians \(m_1,\ldots,m_N\).  The directed edges are
\[
 0B:0\to B,\quad B\star:B\to\star,\quad
 0A:0\to A,\quad AAC:A\to AC,\quad
 AC\star:AC\to\star.
\]

For \(e:v\to w\), let \(F_e\) be the selected global map and put
\begin{equation}
 h_e=p_w\bigl(F_e|_{\partial_+W}\bigr)p_v^{-1}:Y\longrightarrow Y.
 \label{eq:pentagon-boundary-map}
\end{equation}
The common rational Lagrangian is
\begin{equation}
 \Lambda=\lambda_g^Y
 \oplus\bigoplus_{t\notin\{i,j,\ell\}}\mathbb Q[m_t]
 \oplus\operatorname{span}_{\mathbb Q}\{[m_i],[m_j],[m_\ell]\},
 \label{eq:pentagon-lagrangian}
\end{equation}
where the middle sum is zero when \(N=3\).

\begin{inputtheorem}[Selected Walker pentagon with complete markings]
\label{input:geometric-pentagon}
Every \(h_e\) preserves \(\Lambda\) in both directions.  Thus
\begin{equation}
 H_e=C_Y([h_e],0):(Y,\Lambda)\longrightarrow(Y,\Lambda)
 \label{eq:pentagon-walker-edge}
\end{equation}
is a weight-zero Walker endocylinder.  With right factor acting first,
\begin{equation}
 \boxed{
 H_{B\star}H_{0B}
 =H_{AC\star}H_{AAC}H_{0A}
 =C_Y([h_{B\star}h_{0B}],0).}
 \label{eq:geometric-walker-pentagon}
\end{equation}
All five constituent weights, all three seams, and both route weights are
zero.
\end{inputtheorem}

This is the selected-system theorem, two-sided Lagrangian proposition,
relative pentagon, Walker lift, and exact theorem boundary proved in
\cite[Theorem~4.1, Proposition~12.3, Theorems~13.5 and~14.1,
and Section~15]{CompleteMarkedPentagons2026}.  In
particular, the route equality comes from a relative isotopy fixed on the
protected collar, not from equality of homology matrices.

\subsection{Existence of a compatible comparison core}

The proof of the ordinary-cube map \(Q_{K,d}\) in
Section~\ref{trfb1odmscoc:sec-root-reduced-crosswalk} uses the geometric cube
only to obtain its reference compression body.  No cube edge, phase, trace,
square, order, or telescoping relation enters the cap, pairing, reduction, or
kernel arguments.  We now apply the same reference-data argument to vertex
zero of the pentagon.  Because its cap, high handlebody, complement, and spine
are chosen independently, its source module and comparison map receive a core
index and are not identified with the ordinary-cube objects.

\begin{lemma}[Rational Lagrangians are handlebody disk kernels]
\label{lem:rational-lagrangian-cap}
Let \(X\) be a closed oriented surface of genus \(g\), and let
\(\lambda\subset H_1(X;\mathbb Q)\) be a rational Lagrangian.  There is a
parameterized genus-\(g\) handlebody \(B\) such that
\begin{equation}
 \ker\!\left(H_1(X;\mathbb Q)\longrightarrow H_1(B;\mathbb Q)\right)
 =\lambda.
 \label{eq:rational-lagrangian-cap}
\end{equation}
\end{lemma}

\begin{proof}
 The rational disk-kernel is first made integral by intersecting it with the
surface lattice.  A symplectic-basis correction then realizes that primitive
isotropic lattice as the meridian system of a standard handlebody, so the
desired cap is obtained by a mapping-class change of parameterization.

Put \(H=H_1(X;\mathbb Z)\), with its unimodular symplectic intersection
form \(\omega\), and \(L_\lambda=H\cap\lambda\).  Rationality implies that
\(L_\lambda\) has rank \(g\) and spans \(\lambda\).  It is primitive: if
\(nx\in L_\lambda\) for \(0\ne n\in\mathbb Z\) and \(x\in H\), then
\(x=n^{-1}(nx)\in\lambda\), so \(x\in L_\lambda\).  It is isotropic because
\(\lambda\) is.

Choose a basis \(a_1,\ldots,a_g\) of \(L_\lambda\).  Primitivity lets every
homomorphism \(L_\lambda\to\mathbb Z\) extend to \(H\), while unimodularity
identifies \(H\) with \(H^*\).  Hence there are \(b_1,\ldots,b_g\in H\) with
\(\omega(a_i,b_j)=\delta_{ij}\).  If
\(A_{ij}=\omega(b_i,b_j)\), choose an integral matrix
\(C=(c_{ij})\) satisfying \(C^T-C=-A\), and replace
\begin{equation}
 b_i\quad\text{by}\quad b_i'=b_i+\sum_{r=1}^g c_{ri}a_r.
 \label{eq:symplectic-basis-correction}
\end{equation}
Then \(\omega(b_i',b_j')=A_{ij}+c_{ji}-c_{ij}=0\), so
\((a_1,\ldots,a_g,b_1',\ldots,b_g')\) is an integral symplectic basis.
An orientation-preserving mapping class realizes its change from a standard
symplectic basis: elementary Dehn-twist transvections generate the integral
symplectic group.  Parameterize a standard handlebody so that its meridians
map to the \(a_i\).  Its rational disk kernel is
\(\operatorname{span}_{\mathbb Q}\{a_1,\ldots,a_g\}=\lambda\), proving
\eqref{eq:rational-lagrangian-cap}.
\end{proof}

The five edge operators can be compared only after they have been transported
through one shared source-to-TQFT identification.  The next definition
packages the cap, spine, coefficient extension, and reduced comparison map
that must be chosen once and then held fixed on every edge and both routes.

\begin{definition}[Compatible fixed comparison data]
\label{def:comp-q}
A \emph{\(\COMPQ\) core}, denoted \(\mathfrak q\), for the selected pentagon
package consists of the following literal choices and identifications.
\begin{enumerate}
\item The oriented extended surface is the same named object
  \((Y,\Lambda)\), with \(d=g+N\).
\item The reference marking and parameterization are literally
  \((\mathfrak C_0,p_0)\) on the same \(W\).
\item The low cap \(B_g^{(0)}:\varnothing\to(X,\lambda_g)\) has weight zero
  and disk kernel \(\lambda_g\).
\item The reference high handlebody is literally
  \[
    H_{0,d}=B_g\cup_X(W,\mathfrak C_0),
  \]
  with outgoing parameterization \(p_0\), weight zero, and disk kernel
  \(\Lambda\).
\item The complementary high handlebody has weight zero, declared boundary
  Lagrangian \(\Lambda\), glues to \(H_{0,d}\) to give \(S^3\), and uses
  the exact weight-zero normalization
  \(\mathcal D_K^{-1}\in k_{p,K}\cap E_K^\times\).
\item One admissible spine, the exact source-ring inclusion
  \(k_{p,K}\subset E_K\), the core-indexed reduced source
  \[
    \MQd{\mathfrak q}:=E_K\otimes_{F_K}
       \mathcal S^{\mathrm{red}}_{A_K}(H_{0,d}),
  \]
  the two universal-map kernel inclusions---the negligible ideal is killed
  and the descended kernel lies in the zero reduced radical---and the fixed
  isomorphism
  \[
    \Qcore{\mathfrak q}:\MQd{\mathfrak q}\xrightarrow{\sim}
    \VKd=E_K\otimes_{k_{p,K}}V_p(Y,\Lambda)
  \]
  determined by those choices.
\item The same literal \(\Qcore{\mathfrak q}\) and
  \((\Qcore{\mathfrak q})^{-1}\) are used on all five edges and both routes.
  There is no vertex-, edge-, or route-dependent comparison map.
\end{enumerate}
Abstract isomorphism, equality of dimensions, or equality of genus does not
satisfy this definition.  These are auxiliary choices; their existence is
proved next.  No uniqueness or canonicality is included in the definition.
\end{definition}

\begin{proposition}[Existence of compatible comparison data]
\label{prop:comp-q-existence}
For every fixed \(K\geq1\), every tuple \(\mathcal T\) in the stated range,
and every selected five-vertex witness package furnished by
Input Theorem~\ref{input:geometric-pentagon}, there exists a \(\COMPQ\) core
\(\mathfrak q\).
\end{proposition}

\paragraph{Building one comparison core.}
Build the core once at vertex zero: cap the old summand, attach the ordered
product handles, choose a complementary Heegaard side, and use the reduced
pairing to identify the resulting source with the fixed TQFT fibre.  Because
every edge cylinder has the same boundary object \((Y,\Lambda)\), that one
core can then be reused on both routes without introducing edge-dependent
comparison maps.

\begin{proof}
Apply Lemma~\ref{lem:rational-lagrangian-cap} to \(\lambda_g\), and give the
resulting cap Walker weight zero.  Capping the incoming boundary of \(W\)
attaches its \(N\) product \(1\)-handles to \(B_g\), so
\(H_{0,d}=B_g\cup_XW\) is a genus-\(d=g+N\) handlebody.  Its disk kernel
contains \(\lambda_g^Y\) and every product-handle meridian.  The sum in
\eqref{eq:pentagon-lagrangian} is direct and has dimension \(d\), which is
the dimension of a genus-\(d\) handlebody disk kernel; hence the kernel is
exactly \(\Lambda\).

Identify \(H_{0,d}\) with one side of a standard genus-\(d\) Heegaard
splitting of \(S^3\), and pull back the other side as
\(H_{0,d}^{\mathrm c}\).  Give the complement weight zero and declare its
boundary Lagrangian to be \(\Lambda\).  Its actual disk kernel
\(\Lambda^{\mathrm c}\) is complementary to \(\Lambda\) and is not being
identified with it.  The Walker seam is
\[
 \mu_Y(\Lambda,\Lambda,\Lambda^{\mathrm c})=0,
\]
so the glued manifold is the weight-zero \(S^3\).  Proposition
\ref{trfb1odmscoc:prop-root} gives its exact value
\(\mathcal D_K^{-1}\in k_{p,K}\cap E_K^\times\).

Choose a banded trivalent spine in \(H_{0,d}\), and denote the resulting
collection of cap, complement, normalization, and spine choices by
\(\mathfrak q\).  The reduced handlebody
theorem supplies its finite admissible-coloring basis and a nondegenerate
pairing with the complementary reduced skein module.  Put
\[
 \mathscr U^0_{K,d}:=E_K\otimes_{k_{p,K}}
 \mathcal S_{k_{p,K}}(H_{0,d}),\qquad
 \mathscr U^{\mathrm c,0}_{K,d}:=E_K\otimes_{k_{p,K}}
 \mathcal S_{k_{p,K}}(H_{0,d}^{\mathrm c}),
\]
and let \(\mathscr N^0_{K,d}\subset\mathscr U^0_{K,d}\) be the span of the
local \(f_{L-1}\)-relations.  The two weight-zero handlebodies give
surjective universal maps \(q^0\) and \(q^{\mathrm c,0}\), and gluing gives
the exact pairing
\begin{equation}
 \operatorname{ev}_{Y,K}\bigl(q^0(a\otimes x),
 q^{\mathrm c,0}(b\otimes y)\bigr)
 =ab\,\mathcal D_K^{-1}\langle x\cup y\rangle_{A_K}.
 \label{eq:pentagon-core-pairing}
\end{equation}
A local \(f_{L-1}\)-relation pairs trivially with every complementary skein;
surjectivity on the complementary side and TQFT duality therefore put it in
\(\ker q^0\).  The canonical base change and right-exact
quotient identify
\begin{equation}
 \mathscr U^0_{K,d}/\mathscr N^0_{K,d}
 \cong E_K\otimes_{F_K}\mathcal S^{\mathrm{red}}_{A_K}(H_{0,d})
 =\MQd{\mathfrak q}.
 \label{eq:pentagon-core-base-change}
\end{equation}
The same local argument makes the complementary pairing descend.  If a
class in \(\MQd{\mathfrak q}\) maps to zero, then
\eqref{eq:pentagon-core-pairing} makes it pair trivially with every reduced
complementary skein.  Nondegeneracy of that reduced pairing makes the class
zero.  Thus the descended map \(\overline q^0\) is independently surjective
and injective, and is the required
\(\Qcore{\mathfrak q}:=\overline q^0:
\MQd{\mathfrak q}\xrightarrow{\sim}\VKd\).

Every choice in this construction is made at vertex zero and is independent
of every pentagon edge.  Since the five cylinders have the same source and target
\((Y,\Lambda)\), declaring this one \(\Qcore{\mathfrak q}\) to be the
comparison map on all five edges completes all seven clauses.
\end{proof}

\subsection{Transport of the pentagon}

Fix a compatible core \(\mathfrak q\).  Its source module and comparison map are
the indexed objects \(\MQd{\mathfrak q}\) and \(\Qcore{\mathfrak q}\), not
the independently chosen ordinary-cube objects \(\MKd\) and \(Q_{K,d}\).
For \(e\in E_5\), define
\begin{equation}
 \Tcore{e}{\mathfrak q}
 =(\Qcore{\mathfrak q})^{-1}Z_K(H_e)\Qcore{\mathfrak q}
 \in\operatorname{Aut}_{E_K}(\MQd{\mathfrak q}).
 \label{eq:pentagon-operator-definition}
\end{equation}

\begin{lemma}[Zero-weight inverse cylinders]
\label{lem:pentagon-inverses}
For every \(e\in E_5\),
\begin{equation}
 C_Y([h_e^{-1}],0)H_e
 =H_eC_Y([h_e^{-1}],0)
 =C_Y([\operatorname{id}_Y],0).
 \label{eq:pentagon-walker-inverses}
\end{equation}
Consequently
\begin{equation}
 \bigl(\Tcore{e}{\mathfrak q}\bigr)^{-1}
 =(\Qcore{\mathfrak q})^{-1}
 Z_K(C_Y([h_e^{-1}],0))\Qcore{\mathfrak q}.
 \label{eq:pentagon-operator-inverse}
\end{equation}
\end{lemma}

\begin{proof}
For the first composite in \eqref{eq:pentagon-walker-inverses}, the Walker
seam in \eqref{eq:standing-walker-product} is
\[
 \mu_Y((h_e)_*\Lambda,\Lambda,((h_e^{-1})_*)^{-1}\Lambda)
 =\mu_Y(\Lambda,\Lambda,\Lambda)=0.
\]
The reverse composite has the same three Lagrangians.  Both composites
therefore have identity mapping class and weight zero.  Applying \(Z_K\) to
the two cylinder identities in \eqref{eq:pentagon-walker-inverses} gives
mutually inverse linear maps.  Conjugating both identities by the same
\(\Qcore{\mathfrak q}\) gives \eqref{eq:pentagon-operator-inverse}.
\end{proof}

\begin{lemma}[One fixed comparison transports both routes]
\label{lem:pentagon-route-transport}
The two route products satisfy
\begin{align}
 \Tcore{B\star}{\mathfrak q}\Tcore{0B}{\mathfrak q}
 &=(\Qcore{\mathfrak q})^{-1}
 Z_K(H_{B\star}H_{0B})\Qcore{\mathfrak q},
 \label{eq:pentagon-left-transport}\\
 \Tcore{AC\star}{\mathfrak q}\Tcore{AAC}{\mathfrak q}
 \Tcore{0A}{\mathfrak q}
 &=(\Qcore{\mathfrak q})^{-1}
 Z_K(H_{AC\star}H_{AAC}H_{0A})\Qcore{\mathfrak q}.
 \label{eq:pentagon-right-transport}
\end{align}
\end{lemma}

\begin{proof}
Insert \(\Qcore{\mathfrak q}(\Qcore{\mathfrak q})^{-1}\) between
adjacent factors and use strict functoriality.
For example,
\begin{align*}
 \Tcore{AC\star}{\mathfrak q}\Tcore{AAC}{\mathfrak q}
 \Tcore{0A}{\mathfrak q}
 &=(\Qcore{\mathfrak q})^{-1}Z_K(H_{AC\star})
   \bigl(\Qcore{\mathfrak q}(\Qcore{\mathfrak q})^{-1}\bigr)
   Z_K(H_{AAC})\\
 &\quad \bigl(\Qcore{\mathfrak q}(\Qcore{\mathfrak q})^{-1}\bigr)
   Z_K(H_{0A})\Qcore{\mathfrak q}\\
 &=(\Qcore{\mathfrak q})^{-1}
 Z_K(H_{AC\star}H_{AAC}H_{0A})\Qcore{\mathfrak q}.
\end{align*}
The factor order is unchanged.  The two-factor calculation is identical
with one cancellation.
\end{proof}

The pentagon has a different geometry from the disjoint cube: its three
handles are reused along two routes, so its operator statement is imported
from a separately coordinated source with complete markings.  The role of the
comparison map is therefore precise: it transports the already literal geometric
route equality while preserving factor order and the Walker weight.

With one compatible comparison core fixed, the route lemma cancels the
intermediate comparison maps without changing factor order.  The supplied
Walker route equality then gives the operator pentagon.  The theorem that
follows it compares different cores by correctly typed intertwiners.

\begin{theorem}[Fixed-level operator image of the pentagon with complete markings]
\label{thm:operator-pentagon}
For every fixed \(K\geq1\), every tuple \(\mathcal T\) in the stated range,
and every selected witness package furnished by the geometric input, choose
any \(\COMPQ\) core \(\mathfrak q\) supplied by
Proposition~\ref{prop:comp-q-existence}.
Then one has the literal equality
\begin{equation}
 \boxed{
 \Tcore{B\star}{\mathfrak q}\Tcore{0B}{\mathfrak q}
 =\Tcore{AC\star}{\mathfrak q}\Tcore{AAC}{\mathfrak q}
  \Tcore{0A}{\mathfrak q}
 =(\Qcore{\mathfrak q})^{-1}
 Z_K(C_Y([h_{B\star}h_{0B}],0))\Qcore{\mathfrak q}.}
 \label{eq:operator-pentagon}
\end{equation}
There is no projective scalar.  Set
\(r_{K,d}^{\mathfrak q}:=\dim_{E_K}\MQd{\mathfrak q}<\infty\).  In the
reference-spine basis belonging to \(\mathfrak q\), the five operators lie in
\(\operatorname{Mat}_{r_{K,d}^{\mathfrak q}}(E_K)\) and satisfy the same
equality and the inverse formulas \eqref{eq:pentagon-operator-inverse}.
\end{theorem}

\begin{proof}
Apply
\(G\mapsto(\Qcore{\mathfrak q})^{-1}Z_K(G)\Qcore{\mathfrak q}\)
to all three members of
\eqref{eq:geometric-walker-pentagon}.  Lemma~\ref{lem:pentagon-route-transport}
identifies the first two images with the displayed products.  The source
equality already lives in the Walker extension at weight zero, so strict
functoriality introduces no central factor.  The matrix statement follows
only after fixing the finite core-indexed reference-spine basis of
\(\MQd{\mathfrak q}\).
\end{proof}

\begin{theorem}[Change of comparison data]
\label{thm:crosswalk-choice-comparison}
Let two compatible cores \(\mathfrak q_\alpha\) and
\(\mathfrak q_\beta\) for the same fixed \(K\), \(Y\), and \(\Lambda\) give
the source modules and isomorphisms
\[
 \begin{aligned}
 \mathcal M_\alpha&:=\MQd{\mathfrak q_\alpha},\qquad
 Q_\alpha:=\Qcore{\mathfrak q_\alpha}:
 \mathcal M_\alpha\xrightarrow{\sim}\mathcal V,\\
 \mathcal M_\beta&:=\MQd{\mathfrak q_\beta},\qquad
 Q_\beta:=\Qcore{\mathfrak q_\beta}:
 \mathcal M_\beta\xrightarrow{\sim}\mathcal V,
 \end{aligned}
\]
where \(\mathcal V=\VKd\).
Define the comparison in the direction \(\alpha\to\beta\) by
\begin{equation}
 C_{\beta\leftarrow\alpha}:=Q_\beta^{-1}Q_\alpha:
 \mathcal M_\alpha\xrightarrow{\sim}\mathcal M_\beta.
 \label{eq:crosswalk-comparison}
\end{equation}
For every Walker endocobordism \(G\) of \((Y,\Lambda)\) and
\(\gamma\in\{\alpha,\beta\}\),
\begin{equation}
 \rho_\beta(G)C_{\beta\leftarrow\alpha}
 =C_{\beta\leftarrow\alpha}\rho_\alpha(G),
 \qquad
 \rho_\gamma(G):=Q_\gamma^{-1}Z_K(G)Q_\gamma.
 \label{eq:crosswalk-intertwining}
\end{equation}
For a third core \(\mathfrak q_\delta\), with the analogous notation, the
comparisons satisfy
\begin{equation}
 C_{\delta\leftarrow\beta}C_{\beta\leftarrow\alpha}
 =C_{\delta\leftarrow\alpha}.
 \label{eq:crosswalk-cocycle}
\end{equation}
If \(\mathcal M_\alpha=\mathcal M_\beta=\mathcal M\) is literally fixed and
\(C=Q_\alpha^{-1}Q_\beta\), then
\begin{equation}
 \rho_\beta(G)=C^{-1}\rho_\alpha(G)C.
 \label{eq:crosswalk-conjugacy}
\end{equation}
In particular, the five edge operators and both pentagon routes are
simultaneously intertwined.
\end{theorem}

\begin{proof}
Typed cancellation through the common TQFT fibre gives
\begin{align*}
 \rho_\beta(G)C_{\beta\leftarrow\alpha}
 &=Q_\beta^{-1}Z_K(G)Q_\beta Q_\beta^{-1}Q_\alpha\\
 &=Q_\beta^{-1}Z_K(G)Q_\alpha\\
 &=Q_\beta^{-1}Q_\alpha Q_\alpha^{-1}Z_K(G)Q_\alpha
 =C_{\beta\leftarrow\alpha}\rho_\alpha(G).
\end{align*}
Likewise,
\[
 (Q_\delta^{-1}Q_\beta)(Q_\beta^{-1}Q_\alpha)
 =Q_\delta^{-1}Q_\alpha,
\]
which proves \eqref{eq:crosswalk-cocycle}.  Equation
\eqref{eq:crosswalk-conjugacy} is the same identity after the two source
modules have already been identified.  Taking \(G=H_e\) proves the last
assertion.
\end{proof}

\begin{remark}[Independence from the disjoint-cube relations]
The proof uses the root normalization, the reference-data comparison argument,
and strict TQFT functoriality.  It does not use the ordinary disjoint-cube edge, phase,
forward/reverse trace, square, order, or telescoping results.  In particular, the pentagon is not a
formal consequence of commuting disjoint slides.
\end{remark}

%% file: P3/sections/06_scope_and_outlook.tex
\section{Scope and further comparison problems}

Both transport theorems are fibrewise at one fixed \(K\).  The cube uses
pairwise-disjoint positive standard slides with distinct active labels; it
does not cover overlapping sectors, an arbitrary slide groupoid, or Cerf
completeness.  The pentagon uses one selected fully marked three-handle
witness.  Proposition~\ref{prop:comp-q-existence} supplies its comparison
core, and Theorem~\ref{thm:crosswalk-choice-comparison} compares auxiliary
choices by intertwiners rather than literal equality of coordinate matrices.
It proves neither relations among several pentagons nor phase and trace
extensions for the five pentagon edges.

\subsection{Existence and choice control for pentagon comparison maps}

\begin{description}
\item[Existence]  Lemma~\ref{lem:rational-lagrangian-cap} and Proposition
\ref{prop:comp-q-existence} construct a compatible comparison core for every
selected geometric pentagon in the stated range.  The construction uses the
literal selected vertex-zero compression body directly, by choosing its cap
and complementary handlebody and applying the normalized reduced pairing.

\item[Choice control]  Given two comparison maps with the same TQFT target,
Theorem~\ref{thm:crosswalk-choice-comparison} defines the correctly typed
comparison \(Q_\beta^{-1}Q_\alpha:\mathcal M_\alpha\to\mathcal M_\beta\).
All transported endocobordisms intertwine, and comparisons satisfy the
groupoid cocycle law.  If the source module is already literally fixed, this
becomes conjugacy.
\end{description}

The comparison need not be the identity or centralize the operator image, and
it does not identify different geometric witness data.

\subsection{Further comparison problems}

The disjoint-cube branch uses
\cite[Theorem~1.2]{MixedPhaseDisjointHandleslideCubes2026}.
The independent pentagon branch uses
\cite[Theorem~4.1, Proposition~12.3, Theorems~13.5 and~14.1,
and Section~15]{CompleteMarkedPentagons2026}.
These are external geometric source theorems; their geometry is not reproved
in the present paper.

Thus Papers~1 and~2 supply the source relations, while this paper supplies
their normalized transport, coefficient and anomaly control, and typed
comparison intertwiners.  It constructs no cross-level object, refined
theory, closed invariant, or WRT--Habiro--\(\widehat Z\) comparison.  Those
questions require new stabilization, completion, cap, or disk-comparison
input.